\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,top=27mm,bottom=29mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{lmodern,microtype,indentfirst,enumitem}
\usepackage{fancyhdr,xcolor}
\definecolor{links}{RGB}{26,61,99}
\usepackage[unicode,bookmarksnumbered,colorlinks,allcolors=links,
 pdfauthor={Pingzhi Lin},pdftitle={C2-cofiniteness of cosets by rational subalgebras}]{hyperref}
\usepackage{bookmark}
\setlist{topsep=.4em,itemsep=.3em,parsep=0pt}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}

\newcommand{\bD}{\mathbb D}
\newcommand{\vac}{\mathbf 1}
\newcommand{\bo}{\boxtimes}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Com}{\operatorname{Com}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\id}{\operatorname{id}}

\newcommand{\term}[1]{\textnormal{\textit{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\pstep}[2]{\par\addvspace{.6\baselineskip}\textnormal{Step #1.} #2\par\nopagebreak[3]}
\title{\LARGE $C_2$-cofiniteness of cosets by rational subalgebras}
\author{Pingzhi Lin}
\date{}
\begin{document}
\maketitle
\begin{center}
  \textit{Dedicated to my beloved teacher, Buqun Yue}
\end{center}

\begin{abstract}
Let $U$ be a rational $C_2$-cofinite vertex operator subalgebra of a
simple $C_2$-cofinite vertex operator algebra $V$. We allow $U$ and
$V$ to have different conformal vectors. We prove that the commutant
of $U$ in $V$ is simple and $C_2$-cofinite if both algebras are
$\mathbb N$-graded and the conformal vector of $U$ is quasi-primary
of weight two in $V$.
In particular, if $V$ is strongly rational, then so is the commutant.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Let $V$ be a vertex operator algebra (VOA) and let $U$ be a vertex
subalgebra of $V$ with its own conformal vector. The
\term{coset} of $U$ in $V$, or its \term{commutant}, is
\[
 C=\Com_V(U)=\{v\in V\mid u_jv=0\ \text{for all }u\in U,\ j\geq 0\},
 \qquad Y(u,z)=\sum_{j\in\Z}u_j z^{-j-1}.
\]
For a vertex algebra $A$ put
\[
 C_2(A)=\Span_{\C}\{a_{-2}b\mid a,b\in A\},\qquad R_A=A/C_2(A).
\]
We say that $A$ is \term{$C_2$-cofinite} if $\dim R_A<\infty$.
Miyamoto asked whether $C_2$-cofiniteness of $U$ and $V$ implies
$C_2$-cofiniteness of $C$ \cite[slide~5]{Dub}.
The inclusion of $C$ in $V$ induces a map $R_C\to R_V$.
Even when $R_V$ is finite-dimensional, we still have to control
the kernel
\[
                 (C\cap C_2(V))/C_2(C).
\]
An expression of a vector in $C$ as a sum of products $a_{-2}b$
in $V$ need not exhibit any of its factors as vectors in $C$.

We consider this question when $U$ is rational. Throughout the paper
$\N=\{0,1,\dots\}$ and the ground field is $\C$. We write
$L^A(n)=(\omega_A)_{n+1}$ for the Virasoro operators of $A$.
A vertex operator algebra is \term{rational} if every admissible
module is completely reducible. Here an \term{admissible module}
is a weak module $M=\bigoplus_{n\in\N}M(n)$ with
$a_jM(n)\subset M(n+\wt a-j-1)$ for homogeneous $a$, where
$M(k)=0$ for $k<0$. In an \term{$\N$-graded vertex operator algebra}
the grading is by the eigenvalues of $L(0)$. We say it is of
\term{CFT type} if its weight-zero space is spanned by its vacuum.

\begin{theorem}\label{main}
Let $V$ be a simple $\N$-graded $C_2$-cofinite vertex operator
algebra. Let $U\subset V$ be a vertex subalgebra which is a rational
$\N$-graded $C_2$-cofinite vertex operator algebra for a conformal
vector $\omega_U$ satisfying
\begin{equation}\label{intro:compat}
             \omega_U\in V_2,\qquad L^V(1)\omega_U=0 .
\end{equation}
Then $\Com_V(U)$ is simple and $C_2$-cofinite.
\end{theorem}

In Theorem~\ref{main} we do not assume that either algebra is
self-contragredient or of CFT type. The equality
$U=\Com_V(\Com_V(U))$ is also unnecessary. In fact the first
reduction in the proof is to replace $U$ by its double commutant,
without changing the coset or its conformal vector.
For the simplicity assertion in the case of CFT type with
$U=\Com_V(C)$, see \cite[Theorem~2.6(4)]{McMirror}.

We use \term{strongly rational} for a simple, self-contragredient,
rational, $C_2$-cofinite vertex operator algebra of CFT type.
Here \term{self-contragredience} means that the algebra is isomorphic to its
contragredient module. McRae proved the strong rationality of a
$C_2$-cofinite coset for a pair of strongly rational algebras
satisfying the double commutant condition
\cite[Theorem~6.11]{McR}. Combining this result with
Theorem~\ref{main} gives the second assertion below.

\begin{corollary}\label{cor:intro}
Let $U\subset V$ satisfy the assumptions of Theorem~\ref{main}
on $U$ and on the embedding.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $V$ is an $\N$-graded rational $C_2$-cofinite vertex
operator algebra, then $\Com_V(U)$ is $C_2$-cofinite.
\item If $V$ is strongly rational, then $\Com_V(U)$ is strongly
rational.
\end{enumerate}
\end{corollary}

\subsection{The method of proof}

The adjoint $C$-module is the multiplicity space of the vacuum
module for $\Com_V(C)$ in $V$, so $C$ is simple by
Theorem~\ref{density}. To prove $C_2$-cofiniteness, suppose that
$R_C$ is infinite-dimensional. Then there are arbitrarily large
integers $N$ and nonzero functionals
$\Omega$ on the weight space $C[N]$ which vanish on $C_2(C)\cap C[N]$.
Extend each such functional by zero on the other weights of $C$.
The identity
\begin{equation}\label{intro:kill}
             \Omega Y_C(a,z)b\in\C[z^{-1}]
                     \qquad(a,b\in C)
\end{equation}
follows by applying translation to $a$. We shall compare two
consequences of the choice of $\Omega$. The first uses the
vanishing in \eqref{intro:kill}. The second uses the fact that
$V$ is $C_2$-cofinite.

For a finite group acting on a vertex algebra, Riesen used
translations of subsets of the insertions in a product of vertex
operators to study the $C_2$-quotient of the fixed-point algebra
\cite[Sections~3 and~4]{Rie}. For a coset one would like to take
a group of insertions in $V$, regard their product as a field
of $C$, and apply \eqref{intro:kill} in the common translation
variable. The difficulty is to isolate a component of this
product to which \eqref{intro:kill} applies.

Our analysis of the multiplicity spaces builds on two ideas
that Miyamoto presented in his Dubrovnik lecture
\cite[slides~7--13]{Dub} on joint work with Toshiyuki Abe and
Ching Hung Lam. The first is to decompose $V$ as a $U$-module
and work only with the $C$-modules and intertwining operators
that occur in $V$. The second is to recover matrix coefficients
of products of these operators from the rational functions of $V$.
Varying the $U$-vectors gives a linear system whose entries are
conformal blocks of $U$ on the sphere. Solving this system gives
convergence and change of basis formulas on the multiplicity
spaces without requiring a tensor category of $C$-modules.
In Sections~\ref{alg:second} and~\ref{alg:products} we develop
this approach for products with arbitrarily many insertions.

To isolate the component needed for \eqref{intro:kill}, we add
to each group two insertions with mutually dual $U$-labels. We move
one of them with the group and leave the other fixed. In the
component in which the moving insertions fuse to $U$, the common
translation has no pole at infinity on the multiplicity side.
An identity for the coefficients of two fields, \eqref{iso},
allows us to recover a prescribed component of the original
product by bringing the two extra insertions together.

For the other estimate we put norms on the weight spaces of $V$
up to weight $N^2$. In these norms a functional of norm one at
weight $N$ can be tested on a single mode raising weight by at least
a constant times $\sqrt N$, with at most a polynomial loss in $N$.
After multiplication by a factor $e^{t(N-n)}$ for input weight $n$,
this gives a lower bound for the maximum of a family of matrix
coefficients. Translating several groups at once gives an inequality
between these maxima for different numbers of fields. The estimates
for conformal blocks have to be uniform as the number of fields
increases, since we iterate the inequality up to
$\lfloor(\log N)^6\rfloor$ insertions before letting $N$ tend
to infinity.

Proposition~\ref{compat} identifies the conformal vector of $C$.
Proposition~\ref{extension} and Theorem~\ref{density} give the
algebraic reduction and the coefficient identity \eqref{iso}.
The two estimates needed to compare ordinary matrix coefficients
with the functions on multiplicity spaces are Lemma~\ref{ne}
and Proposition~\ref{prop:rows}. We make this comparison in
Lemma~\ref{comparison}. The simultaneous translations are studied
starting in Section~\ref{sec:motion}. The proof of Theorem~\ref{main}
ends in Section~\ref{endmain}, and we prove
Corollary~\ref{cor:intro} in Section~\ref{sec:consequences}.

\subsection{Modules and intertwining operators}

We collect the results on modules that will be used in the proof.
For a vertex operator algebra $A$ we write $\Rep(A)$ for the
category of \term{grading-restricted generalized $A$-modules}.
The generalized eigenspaces of $L^A(0)$ in such a module are
finite-dimensional, and, for each $\lambda\in\C$, the generalized
eigenspaces of weights $\lambda-n$ vanish for all sufficiently
large integers $n$. In an \term{ordinary module} the weight
operator acts semisimply. For an $A$-module $M$ we put
\[
             C_2^A(M)=\Span_{\C}\{a_{-2}w\mid a\in A,\ w\in M\}.
\]
We will also use weak modules, on which no grading is prescribed.
A vertex operator algebra is \term{regular} if every weak module
is a direct sum of simple ordinary modules.

\begin{proposition}\label{input:reg}
Let $A$ be an $\N$-graded $C_2$-cofinite vertex operator algebra.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The objects of $\Rep(A)$ are precisely the finitely generated
weak modules. They have finite length and $\dim M/C_2^A(M)<\infty$
for every $M\in\Rep(A)$.
\item If $A$ is rational, it is regular. There are only finitely many
isomorphism classes of simple modules. The weights of a simple module lie in
$\delta+\N$ for some $\delta\in\Q$.
\item If $A$ is simple and rational, $\Rep(A)$ is a semisimple braided tensor
category with unit $A$. We write $\bo$ for its tensor product at
$1$, using the real logarithm there. For $X,Y,Z\in\Rep(A)$ the
space of intertwining operators of type $\binom{Z}{X\ Y}$ is
naturally isomorphic to $\Hom_A(X\bo Y,Z)$.
For composable intertwining operators the series
\begin{equation}\label{eq:g0}
  \big\langle w',\mathcal Y_1(w_1,z_1)\cdots
                \mathcal Y_q(w_q,z_q)w\big\rangle
\end{equation}
with $w'$ in the graded dual of the output module converges
absolutely for $|z_1|>\cdots>|z_q|>0$ and continues analytically
to the universal cover of
\[
 \{(z_1,\ldots,z_q)\in(\C^\times)^q\mid z_i\ne z_j\ (i\ne j)\}.
\]
Passage from products to iterates and continuation interchanging
two neighboring insertions give the associativity and braiding
isomorphisms, respectively.
\end{enumerate}
\end{proposition}

\begin{proof}
The identification in (i) and finite length follow from
\cite[Proposition~2.11 and its proof]{McR}. Module cofiniteness
is \cite[Lemma~3.2]{CM}, see also
\cite[proof of Lemma~4.9]{CMSY}. By \cite[Theorem~2.7]{Miy} every weak
module admits an admissible grading. A simple weak module is cyclic
and thus belongs to $\Rep(A)$ by (i). Its weight operator is
semisimple since the nilpotent part commutes with the modes and has
nonzero kernel. The finiteness of the list of simple modules follows
from the finite-dimensionality of Zhu's algebra and the classification
by simple top spaces \cite[Theorem~2.5]{Miy}, \cite[Section~2]{Zhu}.
The rationality of conformal weights is \cite[Corollary~5.10]{Miy}.

For (iii) we use \cite[Lemma~3.3]{CM} and the tensor product theory
of Huang, Lepowsky and Zhang \cite[Theorem~11.8]{HLZ},
\cite[Theorem~12.15]{HLZe}. The finiteness hypothesis in
\cite[Lemma~3.3]{CM} uses the span of $a_{-2}b$ with $\wt a>0$.
It follows from $C_2$-cofiniteness by \cite[Lemma~2.10]{McR}.
When $A$ is rational, semisimplicity of $L(0)$ excludes logarithms
from the intertwining operators. We use the tensor product and
braiding in (iii) before making any assertion about duals.
\end{proof}

\subsection{Acknowledgement and AI disclosure}

The author's original motivation for attacking this problem was the
suspicion that it was unlikely to be solved in the near term by traditional methods of
mathematical research (i.e., methods that do not rely heavily on AI),
and that some AI gacha enthusiast would very likely pull a proof soon.

This result was obtained purely by prompting ChatGPT 6.3 Astra and
Dot (nicknamed \emph{Bixie Jianpu}).\footnote{Current state of human understanding of this AI-generated paper: some parts, namely, the
title and abstract.} The author claims no credit for
this result unless someone who subsequently pulls the same result
through heavy reliance on AI wishes to claim to be the first to have obtained it. In that event, the author takes full responsibility for claiming priority over those AI-generated papers, regardless of whether the authors of these papers will actually take full responsibility (as claimed) for the correctness of their results.

The author wishes to express his gratitude to Canghai Yu, Gaofeng Mu,
and especially his teacher, Buqun Yue, for their encouragement.

\section{The two Virasoro actions}\label{sec:algebra}

We keep the hypotheses of Theorem~\ref{main}. We first compare the
gradings on $U$ and $V$. We have to show that $L^V(0)$
agrees with $L^U(0)$ on $U$ and that $L^V(2)\omega_U$ is a
scalar multiple of $\vac$, even when $\dim V_0>1$.

\begin{lemma}\label{alg:cyclic}
If $a,b\in V$ are nonzero, then $Y_V(a,z)b\ne0$. Moreover, for any
nonzero homogeneous $v\in V$,
\begin{equation}\label{alg:orbit}
   V=\Span\{a_n v:a\in V,\ n\in\Z\}.
\end{equation}
In particular $U$ is simple.
\end{lemma}
\begin{proof}
For fixed $a$, locality implies that the kernel of $Y_V(a,z)$ is a
$V$-submodule. Indeed, if $Y_V(a,z)b=0$, then for $c\in V$ and
sufficiently large $l$,
\[
   (z-w)^l Y_V(a,z)Y_V(c,w)b=0
\]
in $V((z))((w))$, where $z-w$ is invertible. The kernel omits the
vacuum when $a\ne0$, so simplicity gives the first assertion.

We recall the argument of \cite[proof of Proposition~2.26]{McOrb}
in the VOA case. The span in \eqref{alg:orbit} is graded. Any homogeneous functional
annihilating it annihilates the iterate $Y_V(Y_V(c,x)a,z)v$.
By associativity the corresponding rational function is zero, so
the functional also annihilates $Y_V(c,w)Y_V(a,z)v$ in the product
expansion with $w=x+z$. Thus the span is stable under all modes and contains $v$,
proving \eqref{alg:orbit}. Finally, by rationality the adjoint
$U$-module is a direct sum of simple submodules. These are ideals by
skew symmetry, and the product of two distinct summands would be zero.
\end{proof}

Put $T=L^V(-1)$ and $R_j=L^V(j)-L^U(j)$ on $V$.

\begin{lemma}\label{alg:sl}
The operators $R_{-1},R_0,R_1$ vanish on $K=\ker R_{-1}$ and commute
with the modes of all elements of $K$. In particular $U\subset K$.
\end{lemma}
\begin{proof}
For $j=-1,0,1$, the commutator formula applied to $\omega_U\in V_2$
with $L^V(1)\omega_U=0$ gives
\[
 [L^V(j),L^U(n)]=(j-n)L^U(j+n),\qquad [R_j,L^U(n)]=0 .
\]
Thus the three $R_j$ satisfy the $\mathfrak{sl}_2$ relations.
The operator $R_1$ lowers ambient weight by one. Also $R_0$ is
diagonalizable since $L^V(0)$ commutes with $L^U(0)$ and $V$ is a
direct sum of ordinary $U$-modules by Proposition~\ref{input:reg}.
Translation on $U$ is the restriction of $T$, by the creation
property. Thus $U\subset K$. As $R_{-1}$ is a derivation, $K$ is
a vertex subalgebra, stable under $R_0$. On $K$ weights for $R_0$
add under all products since
\begin{equation}\label{alg:weight}
 [R_0,Y_V(x,z)]=Y_V(R_0x,z)+zY_V(R_{-1}x,z).
\end{equation}

Suppose $0\ne x\in K$ and $R_0x=kx$. Take $m$ largest with
$R_1^m x\ne0$. Then
\[
  0=R_{-1}R_1^{m+1}x=(m+1)(m-2k)R_1^m x .
\]
Thus $k=m/2\ge0$, and $R_1^m x$ has $R_0$-weight $-k$.
To bound $k$ from above we need a copy of $U$ on which $R_0$
vanishes. Projection of $K$ onto its $R_0$-weight zero subspace is
a vertex algebra homomorphism by additivity and nonnegativity.
It fixes $\vac$ and $\omega_U$, so by Lemma~\ref{alg:cyclic} it
maps $U$ isomorphically onto such a copy $\widehat U$.

Every $R_0$-eigenspace of $V$ is now a weak $\widehat U$-module by
\eqref{alg:weight}. If its eigenvalue is $s$ and it contains
a simple module of lowest weight $\lambda$, the top of this module
has ambient weight $s+\lambda\ge0$. Proposition~\ref{input:reg}
therefore gives $s\ge-\max\lambda$, with the maximum over the
finite list of simple types. Applying this to $s=-k$ bounds $k$.
If $k>0$, successive nonzero products with $x$ would give all
positive multiples of $k$ in $K$, by Lemma~\ref{alg:cyclic}.
Consequently $k=m=0$. The mode commutator formula now gives
$[R_j,Y_V(x,z)]=0$ for $x\in K$ and $-1\le j\le1$.
\end{proof}

\begin{proposition}\label{compat}
The VOA $U$ is simple. The commutant $C=\Com_V(U)$ is an
$\N$-graded VOA with conformal vector $\omega_C=\omega_V-\omega_U$
and central charge $c_V-c_U$. For $n\ge-1$,
\begin{equation}\label{alg:compat}
 L^V(n)|_U=L^U(n)|_U,\qquad L^V(n)|_C=L^C(n)|_C .
\end{equation}
\end{proposition}
\begin{proof}
Simplicity follows from Lemma~\ref{alg:cyclic}. By Lemma~\ref{alg:sl}
and the grading, $R_j\omega_U=0$ for $j\ge-1$ except possibly
$j=2$. Put $a=L^V(2)\omega_U$ and $d=a-\frac12c_U\vac$.
The commutator formula and skew symmetry give
\[
 [L^V(2),L^U(0)]=2L^U(2)+a_1,\qquad a_1\omega_U=L^U(0)a .
\]
Applying the commutator to $\omega_U$ yields
$2a=c_U\vac+2L^U(0)a$, so $L^U(0)d=d$. Skew symmetry in
$Y_V(\omega_U,z)\omega_V=e^{zT}Y_V(\omega_V,-z)\omega_U$
at $z^{-1}$ gives
\[
  L^U(-1)\omega_C=-T\omega_U+2T\omega_U+
               \tfrac16T^3a-L^U(-1)\omega_U=\tfrac16T^3d .
\]
Since $T=L^U(-1)+R_{-1}$ with commuting summands,
$R_{-1}^3d\in L^U(-1)V$.

On the other hand $d\in V_0$ is annihilated by every $U$-mode
of strictly negative weight shift, by Lemma~\ref{alg:sl}. The
same holds for $R_{-1}^3d$. In each simple summand of $V$ such
vectors lie in the lowest weight space. Indeed, a homogeneous
vector of higher weight killed by all lowering modes would
generate a proper submodule, by ordering lowering modes to the
right using the commutator formula. The sum of the lowest weight
spaces meets $L^U(-1)V$ trivially. Hence $R_{-1}^3d=0$.
But $R_1d=0$ and $R_0d=-d$, so
\[
  R_1^2R_{-1}^2d=4d,\qquad R_0R_{-1}^2d=R_{-1}^2d .
\]
As $R_{-1}^2d\in K$, Lemma~\ref{alg:sl} gives $R_{-1}^2d=0$
and hence $d=0$.

Now $R_j\omega_U=0$ for all $j\ge-1$, so all modes of $\omega_C$
commute with those of $\omega_U$. Subtracting the Virasoro
relations shows that the $R_j$ form a Virasoro action of charge
$c_V-c_U$. For each $u\in U$ we have $R_{-1}u=0$, and descending
from large $j$ with $[R_{-1},R_j]=-(j+1)R_{j-1}$ gives
$R_ju=0$ for $j\ge-1$. By skew symmetry $\omega_C\in C$.
Since $L^U(n)C=0$ for $n\ge-1$, this proves \eqref{alg:compat},
including the grading and translation properties on $C$.
\end{proof}

\section{Multiplicity spaces and the double commutant}\label{alg:second}

We will replace $U$ by $\Com_V(C)$. To prove rationality of the
extension, we first prove rigidity of the simple $U$-modules
occurring in $V$.

\subsection{Intertwining operators}\label{sec:multiplicity}

Let $U_i$ represent the simple $U$-modules, with $U_0=U$, and let
$\delta_i$ be the lowest weight of $U_i$. Write $U_i(d)$ for its
space of weight $\delta_i+d$. In particular $U(0)=U_0(0)$ is the
weight-zero space of the unit module. Set
\begin{equation}\label{alg:decomposition}
 W_i=\Hom_U(U_i,V),\qquad S=\{i:W_i\ne0\},\qquad
 V=\bigoplus_{i\in S} U_i\otimes W_i .
\end{equation}
Here $u\otimes f$ denotes $f(u)$, by complete reducibility and
Schur's lemma. As in \cite[Appendix~A]{McMirror}, the $C$-action
is $(c_n f)(u)=c_n(f(u))$, since $C$-modes commute with $U$-modes.
Evaluation at any nonzero $u\in U_i(0)$ embeds $W_i$ into $V$
as a $C$-module. In particular $L^C(0)=L^V(0)-L^U(0)$ acts
diagonally, and evaluation sends its weight space $W_i[h]$
into $V_{\delta_i+h}$. Thus the $W_i$ are ordinary $C$-modules
with a common lower weight bound and a common denominator for
their weights. Evaluation at $\vac$ identifies $W_0$ with the
adjoint $C$-module, with inverse $c\mapsto (u\mapsto c_{-1}u)$.
In particular $U\otimes C$ embeds in $V$ by
$u\otimes c\mapsto c_{-1}u=u_{-1}c$.
This is a VOA map by \eqref{alg:compat} and
$Y_V(c_{-1}u,z)=Y_V(c,z)Y_V(u,z)$, the normal product formula
for commuting fields.

The factorization \eqref{bl:factor} below follows the decomposition
of $Y_V$ into $V$-internal intertwining operators in
\cite[slides~7--9, Theorem~5]{Dub}. Here we use a basis of the
full space of $U$-intertwining operators and do not yet need
linear independence on the $C$-side.

Choose bases $\mathcal Y^k_{ij,\alpha}$ of
$I^k_{ij}=\Hom_U(U_i\bo U_j,U_k)$, using the same symbols for
the corresponding intertwining operators of Proposition~\ref{input:reg}.
For tensoring with
$U_0$ choose the left and right unit isomorphisms.

\begin{lemma}\label{alg:factor}
There are unique $C$-intertwining operators $Z^k_{ij,\alpha}$
of type $\binom{W_k}{W_i\,W_j}$ such that
\begin{equation}\label{bl:factor}
 \pi_kY_V(u\otimes x,z)(v\otimes y)=
 \sum_\alpha\mathcal Y^k_{ij,\alpha}(u,z)v\otimes
                     Z^k_{ij,\alpha}(x,z)y ,
\end{equation}
where $\pi_k$ projects onto $U_k\otimes W_k$ and the inputs have
types $i,j$. With a unit label on the left or right, the corresponding
$Z$ is the module vertex operator or the creation intertwining
operator, respectively.
\end{lemma}
\begin{proof}
Take $x\in W_i[a]$, $y\in W_j[h]$ and $\eta\in W_k[r]^*$,
extended by zero on other weights. Applying $\id\otimes\eta$ to
the left side of \eqref{bl:factor} gives a field $Q(u,z)v$.
As in \cite[Lemma~B.1]{McMirror}, it satisfies the $U$-Jacobi
identity. The $L^U(0)$-commutator and total grading give
\[
 zQ(L^U(-1)u,z)=z\partial_z Q(u,z)+(a+h-r)Q(u,z).
\]
Thus $z^{a+h-r}Q$ is a $U$-intertwining operator. Its coordinates
in the chosen basis define the matrix entries
$\eta(Z^k_{ij,\alpha;r,h}(x)y)$, where we use the convention
\begin{equation}\label{alg:mode}
 Z(x,z)y=\sum_r z^{r-h-a}Z_{r,h}(x)y,\qquad
 Z_{r,h}(x)\colon W_j[h]\longrightarrow W_k[r].
\end{equation}
The lower bound on $r$ gives truncation.

On homogeneous $U$-inputs and a homogeneous output functional
the $\mathcal Y^k_{ij,\alpha}$ give scalar multiples of a common
monomial. The rows of scalars span $(I^k_{ij})^*$ by linear
independence. Consequently the $C$-Jacobi identity for $Y_V$
gives the Jacobi identity separately for each $Z$ in
\eqref{bl:factor}. Subtracting the derivative on the $U$ factor
from the total derivative gives
$\partial_z Z(x,z)=Z(L^C(-1)x,z)$ by the same argument.
The unit assertions follow by restricting to $C$ and using
skew symmetry, with right unit field
$y\mapsto e^{zL^C(-1)}Y_{W_i}(y,-z)x$ for $y\in C$.
\end{proof}

\subsection{Rigidity and extensions}

\begin{theorem}\label{alg:ep}
In a finite semisimple $\C$-linear braided monoidal category with
simple unit, a simple object $X$ is rigid if the unit is a summand
of $Y\bo X$ for some $Y$.
\end{theorem}
\begin{proof}
This is \cite[Theorem~1.1]{EP}. Indeed the category is additive
and idempotent complete. If $l$ bounds the lengths of all
$X\bo Z$ for simple $Z$, then the length of $X^{\bo n}$ is
at most $(1+l)^n$. Hence $\dim\operatorname{End}(X^{\bo n})$
is at most $(1+l)^{2n}<n!$ for large $n$, as required there.
\end{proof}

\begin{lemma}\label{alg:rigid}
Each $U_i$ with $i\in S$ has a dual $U_{i^*}$ with $i^*\in S$.
The full subcategory $\mathcal R$ of $\operatorname{Rep}(U)$
generated by these modules under finite direct sums, tensor
products and direct summands is a fusion category.
\end{lemma}
\begin{proof}
For a nonzero homogeneous $v=u\otimes x$ of type $i$,
\eqref{alg:orbit} gives a field of some type $j\in S$ with
nonzero projection to $U\otimes C$ on $v$. By \eqref{bl:factor}
there is a nonzero morphism $U_j\bo U_i\to U$. It splits by
Propositions~\ref{compat} and~\ref{input:reg}. Theorem~\ref{alg:ep}
gives rigidity of $U_i$, and the morphism corresponds to a nonzero
map from $U_j$ to the simple dual of $U_i$. Tensor products and sums of
rigid objects are rigid, and a summand has dual given by splitting
the transposed idempotent. This proves the lemma.
\end{proof}

We use categorical duals with evaluation $e_i$ and coevaluation
$b_i$ in the order
\begin{equation}\label{alg:triangle}
 \begin{gathered}
 e_i\colon U_{i^*}\bo U_i\to\mathbf1,\qquad
 b_i\colon\mathbf1\to U_i\bo U_{i^*},\\
 (\id_{U_i}\bo e_i)(b_i\bo\id_{U_i})=\id_{U_i}.
 \end{gathered}
\end{equation}
Here $\mathbf1$ denotes the tensor unit $U$, and we suppress associativity and unit
isomorphisms. We reserve the prime for the contragredient module
of a VOA.

\begin{theorem}\label{alg:csz}
Let $B$ be an algebra in a fusion category $\mathcal F$ over $\C$
with no nonzero nilpotent two-sided ideal. Then $B$ is a finite
product of simple algebras and both its left and its right module
categories are semisimple. Moreover its multiplication
$\mu\colon B\bo B\to B$ admits a $B$-bimodule section.
\end{theorem}
\begin{proof}
By \cite[Theorem~7.1]{CSZ}, $B$ has the asserted decomposition
and is exact. Thus $P\bo X$ is projective as a right $B$-module
for each projective $P\in\mathcal F$ and right $B$-module $X$.
Taking $P=\mathbf1$ proves semisimplicity. Reversing the tensor
product proves the assertion for left modules.

For the last assertion consider the category of right modules as
a left $\mathcal F$-module category. It is finite since each simple
is a quotient of some $Z\bo B$ with $Z$ simple. The category of
module endofunctors of a finite semisimple module category over
a fusion category is semisimple by \cite[Theorem~2.16]{ENO}.
Apply this to the natural transformation
\[
    X\bo B\xrightarrow{\ \rho_X\ }X
\]
given by the action, where the source is free on the underlying
object of $X$. This is a morphism of module functors and is
pointwise surjective, hence an epimorphism. For a section $s$ in
this functor category, $\sigma=s_B$ is right linear. Naturality
for $\mu$ and $s_{B\bo B}=\id_B\bo s_B$ give
\[
 \sigma\mu=(\mu\bo\id_B)(\id_B\bo\sigma).
\]
This is left linearity.
\end{proof}

\begin{proposition}\label{extension}
With $D=\Com_V(C)$, we have
\begin{equation}\label{alg:D}
 U\subseteq D,\qquad \Com_V(D)=C,\qquad
 L^V(n)|_D=L^U(n)|_D\quad(n\ge-1).
\end{equation}
With conformal vector $\omega_U$, $D$ is a simple, rational,
$C_2$-cofinite $\N$-graded VOA.
\end{proposition}
\begin{proof}
Commutation is symmetric by skew symmetry, and $L^C(n)D=0$ for
$n\ge-1$. Thus \eqref{alg:D} follows from Proposition~\ref{compat}.
In particular $D$ is a conformal extension of $U$ and is a finite
direct sum of simple $U$-modules, since each of the finitely many
possible lowest weight spaces is finite dimensional. Hence
$D\in\mathcal R$ by Lemma~\ref{alg:rigid}, and
$C_2^U(D)\subseteq C_2(D)$ gives $C_2$-cofiniteness by
Proposition~\ref{input:reg}.

The intertwining operator $Y_D$ corresponds to a multiplication
$\mu\colon D\bo D\to D$ with unit $\iota\colon U\to D$ the
inclusion. Indeed the product and iterate of $Y_D$ agree for
$z_1>z_2>z_1-z_2>0$, so the two composites of $\mu$ agree under
the associator. Skew symmetry gives commutativity and the vacuum
property gives the unit, as in \cite[Theorem~3.2 and Remark~3.3]{HKL}.
For any nonzero subobjects $P,Q\subseteq D$, restriction of $\mu$
to $P\bo Q$ is nonzero by Lemma~\ref{alg:cyclic} applied to the
corresponding restriction of $Y_D$. Thus every power of a nonzero
ideal is nonzero. Theorem~\ref{alg:csz} applies, and two distinct
direct factors would multiply to zero. It follows that $D$ is simple
as an algebra object and hence as a VOA, since a VOA ideal is a
$U$-submodule stable under $\mu$.

Let $X$ be a grading-restricted generalized $D$-module. Restriction
to $U$ preserves the grading. By tensor associativity as for $\mu$,
$Y_X$ defines a left action $\rho_X\colon D\bo X\to X$ in
$\operatorname{Rep}(U)$. The section $\sigma$ of $\mu$ given by
Theorem~\ref{alg:csz} in $\mathcal R$ remains a bimodule map in
$\operatorname{Rep}(U)$. Consequently
\[
 t_X=(\id_D\bo\rho_X)(\sigma\iota\bo\id_X)\colon X\to D\bo X
\]
is a left module map with $\rho_Xt_X=\id_X$. Indeed the two
actions on $\sigma\iota$ give the same map $\sigma$ by bimodule
linearity. If $p\colon Y\to X$ is a surjection of such VOA
modules, choose a $U$-linear section $f$. Then
$\rho_Y(\id_D\bo f)t_X$ is a $D$-linear section of $p$.
A map commuting with the algebra action commutes with all modes
by the intertwining operator correspondence. Since the underlying
$U$-module has finite length, this proves complete reducibility.
Every cyclic weak $D$-module is grading-restricted generalized by
Proposition~\ref{input:reg}. Every weak module is a sum of cyclic
modules, hence a sum of simple modules. This proves rationality.
\end{proof}

For the rest of the proof of Theorem~\ref{main} we write $U$ for
$D$. By Proposition~\ref{extension}, $\omega_U$ and $C$ are
unchanged, and now $\Com_V(C)=U$. We use \eqref{alg:decomposition},
Lemma~\ref{alg:factor} and Lemma~\ref{alg:rigid} for this new $U$,
with all simple labels and bases chosen anew.

\section{Products and their coefficients}\label{alg:products}

To recover the vacuum from two insertions, we need to prescribe
their product at one weight in every summand of
\eqref{alg:decomposition}. We first prove that products of the
$Z$'s admit analytic continuation. This step uses the tensor
category of $U$ and rational functions for $V$.

\subsection{Analytic continuation}

Fix $x_j\in W_{i_j}[a_j]$ for $1\le j\le q$, $w\in W_b[h]$ and
$\eta\in W_d[h']^*$. Set
\[
 \mathcal T=\Hom_U(U_{i_1}\bo\cdots\bo U_{i_q}\bo U_b,U_d).
\]
Use the basis of right-associated composites of the $\mathcal Y$'s,
indexed by $\boldsymbol\alpha$ including all intermediate labels.
For $|z_1|>\cdots>|z_q|>0$ consider the formal \term{column}
\begin{equation}\label{bl:column}
  \Psi_{\boldsymbol\alpha}(z)=
   \eta\bigl(Z_1(x_1,z_1)\cdots Z_q(x_q,z_q)w\bigr),
\end{equation}
where each $Z_j$ is taken at the corresponding vertex.
A term with intermediate weights $H_1,\ldots,H_{q-1}$ has monomial
$\prod_j z_j^{H_{j-1}-H_j-a_j}$, where $H_0=h'$ and $H_q=h$.
Missing multiplicity spaces give zero entries. The column gives
coordinates of a vector in $\mathcal T$ since in \eqref{bl:factor}
the coordinates change by the inverse of the basis change.

For homogeneous $U$-vectors $u_1,\ldots,u_q,u_{\rm in}$ of the given
types and a homogeneous functional $u_d'$ on $U_d$, write $u$
for this tuple. The corresponding \term{row} $B_u$ has entries
$u_d'(\mathcal Y_1(u_1,z_1)\cdots\mathcal Y_q(u_q,z_q)u_{\rm in})$.
By Proposition~\ref{input:reg} these rows converge in radial
order and continue to the universal cover of
\[
 \mathcal X_q=\{z\in(\C^\times)^q:z_j\ne z_k\text{ for }j\ne k\}.
\]
We take real logarithms on the ordered positive ray and continue
all powers along the same paths. The rational function $R_u$ given
by the corresponding $V$-product on $u_{\rm in}\otimes w$ with output
$u_d'\otimes\eta$ satisfies
\begin{equation}\label{alg:row}
 R_u(z)=B_u(z)\Psi(z)
\end{equation}
formally by \eqref{bl:factor}. Both gradings are bounded below,
so each fixed tuple of intermediate total weights gives only
finitely many terms in this multiplication.

For $q=2$, \eqref{alg:row} is the system used by Miyamoto for
four-point functions \cite[slides~10--11]{Dub}. As Miyamoto
observed, one can vary the $U$-vectors to avoid a zero of a
particular determinant. Lemma~\ref{alg:span} establishes the
requisite pointwise spanning property for arbitrary $q$.
With our row and column conventions, the inverse transpose
relation between the two associativity matrices in
\cite[slide~13, Theorem~7]{Dub} takes the form $B\mapsto BG$,
$\Psi\mapsto G^{-1}\Psi$ in Proposition~\ref{bl:continuation}.

\begin{lemma}\label{alg:span}
The coefficients of
$(\mathcal Y^k_{ij,\alpha}(u,z)v)_{k,\alpha}$ for all $u,v$
span $\bigoplus_{k,\alpha}U_k$. At every point on the universal
cover the rows $B_u$ span $\mathcal T^*$.
\end{lemma}
\begin{proof}
The coefficient span is a submodule by the mode commutator
formula. A proper submodule would be annihilated by a nonzero
map to a simple module, contradicting independence of the
corresponding intertwining operators. Thus taking coefficients
of the innermost intertwining operators allows arbitrary vectors
in each copy separately. Repeating this argument shows that
no nonzero vector in $\mathcal T$ gives zero formal products on
all inputs. If the rows at a point annihilated such a vector,
they would do so to every order there, since differentiation in
$z_j$ replaces $u_j$ by $L^U(-1)u_j$. Continuation back to the
product region and uniqueness of Laurent expansions on a common
root cover give a contradiction.
\end{proof}

\begin{proposition}\label{bl:continuation}
The series \eqref{bl:column} converges normally in radial order
on each branch and extends holomorphically to the universal
cover of $\mathcal X_q$. Under changes of order or association
with row matrix $B\mapsto BG$, the column changes by
$\Psi\mapsto G^{-1}\Psi$, with $G$ given by the braiding and
associativity isomorphisms for $U$ along the chosen paths.

In a basis first combining sites $k,l$, put $z_k=z_l+\xi$.
The part of the column with inner label $(m,\alpha)$ is
\begin{equation}\label{bl:pair}
 \sum_r \xi^{r-a_k-a_l}
   \Psi_{\rm red}\bigl(\ldots,
   Z^m_{i_k i_l,\alpha;r,a_l}(x_k)x_l,\ldots\bigr).
\end{equation}
The two sites are replaced by one of type $m$ at $z_l$,
and $r$ ranges over the weights of $W_m$. For $u_k,u_l$ of weights $s_k,s_l$, the entry of the row
with this inner label and a given outer basis vector is
\begin{equation}\label{alg:rowpair}
 \sum_{\lambda}\xi^{\lambda-s_k-s_l}
 B_{\rm red}\bigl(\ldots,[z^{\lambda-s_k-s_l}]
        \mathcal Y^m_{i_k i_l,\alpha}(u_k,z)u_l,\ldots\bigr),
\end{equation}
where $\lambda$ runs over the weights of $U_m$ and $B_{\rm red}$
is the entry for the outer basis vector. Both expansions converge locally
on a finite root cover of the punctured disc in $\xi$.
\end{proposition}
\begin{proof}
By homogeneity set $z_1=1$. Take a common denominator $p$ of
all weights and use $t_j=(z_{j+1}/z_j)^{1/p}$. The exponent
of $t_j$ in \eqref{bl:column} is
$p(H_j-h-\sum_{l>j}a_l)$, bounded below independently of
the other weights. After multiplication by monomials the
column is therefore a formal power series at $t=0$, and the
rows and rational entries are convergent power series there.
Choose a nonzero square minor of size $\dim\mathcal T$ by
Lemma~\ref{alg:span}. Cramer's rule in \eqref{alg:row}
expresses each formal power series as a quotient of convergent
ones. Such a quotient converges by Weierstrass division
after a generic linear change of variables, since uniqueness
of formal division forces the remainder to vanish.

All augmented minors of size $\dim\mathcal T+1$ of the rows
$(B_u,R_u)$ thus vanish near the origin and by continuation
on the universal cover. Lemma~\ref{alg:span} gives invertible
minors locally everywhere. The resulting solutions of
\eqref{alg:row} agree by uniqueness. On $0<|t_j|<1$ the rows
and rational entries are single-valued, hence so is the solution.
Its Laurent series converges normally there and agrees near
the origin with \eqref{bl:column}. This also proves the
transformation rule since the $V$ rational functions agree
under exchange. In particular the row transformations for
adjacent exchanges are those for two intertwining operators
in Proposition~\ref{input:reg}. Indeed taking Laurent
coefficients in the other variables at separated radii fixes
the exterior modes and leaves the two-operator identity.
The innermost loop about zero gives the double braiding
with $U_b$.

For two sites take $z_l=1$ and start with $\xi>0$ small.
In the iterate basis, associativity for $U$ gives convergent
row expansions in $\xi^{1/p}$ with finite principal parts.
The iterate of the $V$-product gives \eqref{alg:row} formally
in this basis with precisely \eqref{bl:pair} as column, by
\eqref{bl:factor}. An invertible minor at a nearby point has
nonzero determinant as a germ. Inversion in the field of
convergent Laurent series in $\xi^{1/p}$ proves convergence
and identifies the column with the continued solution.

For more sites put the pair next to one another in radial order,
again with $z_l=1$. Let the other variables range over mutually
disjoint concentric annuli about zero, each lying in $|z|>1+\epsilon$
or $|z|<1-\epsilon$, where $0<\epsilon<1$. Start with
$0<\xi<\epsilon$. On the $p$th root covers of the exterior
variables the radial expansions are single-valued. This remains
true as we continue on the universal cover of $0<|\xi|<\epsilon$,
since the exterior loops commute with the $\xi$-loop in this
product domain. We can therefore continue each exterior Laurent
coefficient by integrating on the same circles throughout.

First take these coefficients in the rows. For fixed exterior
labels the exterior modes give a homogeneous input and a
homogeneous output functional for the two remaining intertwiners.
Thus each coefficient returns to its initial value after $p$
turns in $\xi$, by the two-site iterate. Uniqueness of Laurent
expansions in the exterior variables gives the same conclusion
for every row. Since the $R_u$ are single-valued and the rows
span $\mathcal T^*$ by Lemma~\ref{alg:span}, \eqref{alg:row}
then gives the same conclusion for the column.

We now have a product of root covers on which the exterior
coefficient integrals and the integral in $\xi^{1/p}$ can be
interchanged. Taking the exterior coefficients first in the
column likewise leaves a product of two fields by \eqref{alg:mode}.
The two-site calculation, with the exterior labels unchanged,
therefore identifies the exterior Laurent coefficients of each
power of $\xi^{1/p}$ with those of the reduced products in
\eqref{bl:pair} and \eqref{alg:rowpair}, including the vanishing
below the stated ranges. Laurent uniqueness gives both formulas
on the annuli. Finally continue the coefficient integrals in the
remaining positions, shrinking the $\xi$-circle to avoid all
other marked points and undoing the normalization $z_l=1$ by
homogeneity.
\end{proof}

\subsection{Density on finitely many weight spaces}

For each weight $h$ put $M_h=\bigoplus_{i\in S}U_i\otimes W_i[h]$,
allowing $M_h=0$. Fix a finite set $H$ of rational numbers
containing $0,1$ and put $M=\bigoplus_{h\in H}M_h$ in $\mathcal R$.
For homogeneous $x\in W_i$ define
\begin{equation}\label{alg:T}
 \begin{gathered}
 T_x^{r,h}\colon U_i\bo M_h\longrightarrow M_r,\\
 T_x^{r,h}|_{U_i\bo(U_j\otimes W_j[h])}
    =\sum_{k,\alpha}\mathcal Y^k_{ij,\alpha}\otimes
                          Z^k_{ij,\alpha;r,h}(x).
 \end{gathered}
\end{equation}
We use these maps also for weights outside $H$. With the duality
convention of \eqref{alg:triangle}, write
\[
 \widehat T_x^{r,h}=(T_x^{r,h}\bo\id_{M_h^*})
                (\id_{U_i}\bo b_{M_h})\colon U_i\to M_r\bo M_h^* .
\]
Here $b_{M_h}$ is coevaluation. Let $A_{r,h}$ be the sum of the
images of these maps over all $i,x$, and set
\begin{equation}\label{alg:A}
 A=\bigoplus_{r,h\in H} A_{r,h}\ \subseteq\ M\bo M^* .
\end{equation}
Each sum of images is already a finite sum since the target has
finite length.

\begin{lemma}\label{alg:closure}
The object $A$ is a unital subalgebra of $M\bo M^*$, with
multiplication induced by $\id_M\bo e_M\bo\id_{M^*}$.
\end{lemma}
\begin{proof}
The vacuum gives the identity of each $M_h$, hence their sum
gives the unit $b_M$. Fix homogeneous $x\in W_i$, $y\in W_j$
and endpoints $r,h\in H$. In
$\Hom_U(U_i\bo U_j\bo M_h,M_r)$ consider the subspace of maps
whose transposes $U_i\bo U_j\to M_r\bo M_h^*$ factor through
$A_{r,h}$. The product at $1,z$ gives the series
\[
 \sum_s z^{s-h-\wt y} T_x^{r,s}(\id_{U_i}\bo T_y^{s,h}),
\]
summed over all intermediate weights. It converges by
Proposition~\ref{bl:continuation} applied in the finitely many
endpoint coordinates. In the iterate expansion \eqref{bl:pair}
each term has the form
\[
 (1-z)^{t-\wt x-\wt y} z^{r-h-t}
 T_{w}^{r,h}(\mathcal Y^k_{ij,\alpha}\bo\id_{M_h}),
 \qquad w=Z^k_{ij,\alpha;t,\wt y}(x)y .
\]
Each such term belongs to the indicated subspace. Applying a
functional vanishing on the subspace and continuing to $0<z<1$
shows that every product coefficient belongs to it as well.
For $s\in H$ the transpose of the coefficient is the product of
$\widehat T_x^{r,s}$ and $\widehat T_y^{s,h}$.
Since tensoring preserves epimorphisms in $\mathcal R$,
this proves closure.
\end{proof}

\begin{theorem}\label{density}
For every $H$ as above,
\begin{equation}\label{alg:full}
  A=M\bo M^*,\qquad
  \Span\{T_x^{r,h}:x\in W_i\text{ homogeneous}\}
   =\Hom_U(U_i\bo M_h,M_r)
\end{equation}
for $r,h\in H$ and each simple $U_i$ in $\mathcal R$. The modules $W_i$, $i\in S$,
are simple and pairwise inequivalent. The set $S$ is closed under
fusion, and the $Z^k_{ij,\alpha}$ for $i,j,k\in S$ are linearly
independent as $\alpha$ varies.
\end{theorem}
\begin{proof}
We first show that $M$ is simple as a left $A$-module.
A nonzero submodule $N$ is stable under the projections onto
$M_h$ by Lemma~\ref{alg:closure}. Thus it contains a copy
$U_j\otimes y$ for some $0\ne y\in W_j[h]$.
For each $r\in H$ and homogeneous $x\in W_i$, the composite
\[
 U_i\bo U_j\xrightarrow{\ \id\bo(\id\otimes y)\ }
 U_i\bo M_h\xrightarrow{\ T_x^{r,h}\ } M_r
 \longrightarrow M_r/(N\cap M_r)
\]
is zero. By \eqref{alg:T} and independence in each $I^k_{ij}$,
all the vectors $Z^k_{ij,\alpha;r,h}(x)y$ belong to the
corresponding multiplicity spaces of $N\cap M_r$.
Fix a nonzero homogeneous $v=u\otimes y$. By \eqref{bl:factor},
the projection to $M_r$ of every $a_n v$ lies in $N\cap M_r$.
These projections span $M_r$ by \eqref{alg:orbit}, so $N=M$.

If $J$ is a nilpotent ideal in $A$, the image $JM$ is a
submodule. Equality $JM=M$ would imply $J^lM=M$ for every
$l$, so $JM=0$. Transposing the zero action $J\bo M\to M$
gives the inclusion $J\to M\bo M^*$, whence $J=0$.
Theorem~\ref{alg:csz} now gives semisimplicity of the left
$A$-module category.

We next determine the maps $f\colon M\bo X\to M$ of left
$A$-modules for $X\in\mathcal R$. Let $j_0\colon\mathbf1\to M_0$
denote the copy $U\otimes\C\vac$. By creation in
Lemma~\ref{alg:factor},
\[
  T_x^{r,0}(\id_{U_i}\bo j_0)\colon u\longmapsto u\otimes x
       \qquad (x\in W_i[r]).
\]
Thus $f$ is determined by $g=f(j_0\bo\id_X)$. The projection
onto $M_0$ fixes $g$, and $T_{\omega_C}^{1,0}=L^C(-1)|_{M_0}$
annihilates $g$ since it annihilates $j_0$. This is where we use $1\in H$. On $V$ we have
\begin{equation}\label{alg:ker}
 \ker L^C(-1)=\Com_V(C)=U .
\end{equation}
Indeed, on a vector in the kernel descend from high modes by
$[L^C(-1),c_n]=-n c_{n-1}$ for $c\in C$. Thus $c_n v=0$ for
$v\in\ker L^C(-1)$ and $n\ge0$. The converse uses $\omega_C$,
and the last equality is Proposition~\ref{extension} with the
new notation. Hence $g$ factors through $j_0$, even when
$\dim C[0]>1$. We have proved
\begin{equation}\label{alg:hom}
 \Hom_A(M\bo X,M)=\id_M\bo\Hom_{\mathcal R}(X,\mathbf1).
\end{equation}
Using a right dual $Y^\vee$ with evaluation $Y\bo Y^\vee\to\mathbf1$
and applying \eqref{alg:hom} to $X\bo Y^\vee$ gives
\[
 \Hom_A(M\bo X,M\bo Y)=\id_M\bo\Hom_{\mathcal R}(X,Y).
\]
The inclusion in \eqref{alg:A} is left $A$-linear by
Lemma~\ref{alg:closure}. By semisimplicity take an $A$-linear
projection with kernel $A$ on $M\bo M^*$. It has the form
$\id_M\bo p$, and $(\id_M\bo p)b_M=0$ since $b_M$ is the unit
of $A$. The duality identities give $p=0$.

This proves the first equality in \eqref{alg:full}. A finite
sum of the defining maps onto $A_{r,h}=M_r\bo M_h^*$ splits in
$\mathcal R$. Composing the splitting with any map from $U_i$
and using Schur's lemma proves the second equality after
transposition. Taking $i=0$ gives arbitrary maps
$W_j[h]\to W_j[r]$ independently for all $j$, by linear
combinations of $C$-modes. Since $H$ is arbitrary and module
maps preserve weights, this proves simplicity and inequivalence.

Finally take $j,k\in S$ and choose $h,r$ with
$W_j[h],W_k[r]\ne0$. For each simple $U_i$ in $\mathcal R$,
\eqref{alg:full} gives all elements of
\[
  I^k_{ij}\otimes\Hom_{\C}(W_j[h],W_k[r])
\]
in the corresponding component of \eqref{alg:T}. Thus
$I^k_{ij}\ne0$ implies $i\in S$, and no scalar relation among
the $Z^k_{ij,\alpha}$ is possible. Applying this implication
to $I^k_{ij}\cong\Hom_U(U_i,U_k\bo U_j^*)$ and using
Lemma~\ref{alg:rigid} proves fusion closure.
\end{proof}

\begin{corollary}\label{alg:isolate}
For $i\in S$ fix $0\ne y_i\in W_i[a]$. There are finitely many
homogeneous $x_\nu\in W_{i^*}$ and $c_\nu\in\C$ such that
\begin{equation}\label{iso}
 \sum_\nu c_\nu T_{x_\nu}^{0,a}
     (\id_{U_{i^*}}\bo(\id_{U_i}\otimes y_i))=j_0 e_i .
\end{equation}
Here $j_0$ includes $U$ as $U\otimes\C\vac$ in $M_0$.
\end{corollary}
\begin{proof}
Take $H$ containing $0,1,a$. Extend the right side to a morphism
on $U_{i^*}\bo M_a$ by zero on a complement and apply
Theorem~\ref{density}. In the pair expansion \eqref{bl:pair}
at $z+\xi,z$ with $z$ fixed, \eqref{iso} takes the constant
term of the sum of the columns multiplied by
$c_\nu\xi^{\wt x_\nu+a}$. This selects the vacuum itself in
the unit channel and zero in every other channel.
\end{proof}

\section{Norms on the homogeneous subspaces of \texorpdfstring{$V$}{V}}
\label{sec:energy}

The estimate in this section concerns a single $\N$-graded
$C_2$-cofinite vertex operator algebra $V$. We use it first to
bound the matrix coefficients of a product of fields and then to
find a large coefficient of one field. The norms will depend on
a positive integer $N$.

For homogeneous $a$ of weight $h$ write
\begin{equation}\label{eq:mode}
    a(q)=a_{h-1+q},\qquad a(q)V_n\subseteq V_{n-q}.
\end{equation}
We call $q$ the \term{physical index}, to distinguish it from
the index in $Y(a,z)=\sum_j a_jz^{-j-1}$. Thus $a(0)=o(a)$
preserves weights. The same convention applies to modules.

\subsection{Expansion of a mode}

Choose a finite set $E$ of homogeneous vectors whose images, together
with the vacuum class, span $R_V$. Include representatives for
weight zero modulo $\C\vac$. For an integer $\ell\ge2$ assign
each occurrence of a mode of $a\in E$ degree
\[
                         g(a)=\ell\wt a+1.
\]
The degree of a word is the sum of these integers. In particular
a weight-zero letter has positive degree. We count the identity
operator as an empty word.

\begin{lemma}\label{expansion}
A homogeneous vector $v$ of weight $h$ is a linear combination of
iterated normally ordered products of derivatives of elements of $E$
and the vacuum, of degree at most $\ell h+1$. In counting the degree
we ignore derivatives. For a fixed such expression, expand $v(q)$
on an ordinary module between levels $l$ and $l-q$, both in $[0,H]$,
where levels are measured from a lowest weight. The number of terms
and the sum of the absolute values of their scalar coefficients
are bounded by $(H+2)^c$. Every intermediate level is at most
$\max(l,l-q)+c$. The constant $c$ depends on the expression.
\end{lemma}
\begin{proof}
At weight zero the spanning property gives the assertion. At weight
$h>0$ the remaining terms after using the representatives have the
form $a_{-2}b$ with $\wt a+\wt b=h-1$. Since
$a_{-2}b=(L(-1)a)_{-1}b$, induction bounds their degree by
$\ell(h-1)+2\le\ell h$. For the estimate use
\begin{equation}\label{eq:normal}
 (a_{-1}b)_k
       =\sum_{j<0} a_j b_{k-1-j}
            +\sum_{j\ge0} b_{k-1-j}a_j .
\end{equation}
In the first sum the left mode has weight gain at least zero,
so the intermediate level is at most the output level. In the
second sum the right mode has gain at most $\wt a-1$. Excluding
negative intermediate levels leaves $O(H+1)$ choices of $j$,
and the indices have size $O(H+1)$. Differentiation multiplies
the coefficient by a polynomial in the index. Applying this
argument at each normal product proves the bounds.
\end{proof}

For two letters of $E$ we have
\begin{equation}\label{eq:shorter}
 [a_j,b_k]=\sum_{i\ge0}\binom ji (a_i b)_{j+k-i},\qquad
 \ell\wt(a_i b)+1=g(a)+g(b)-\ell(i+1)-1
\end{equation}
whenever $a_i b\ne0$. Hence the terms in the commutator,
expanded by Lemma~\ref{expansion}, have strictly smaller degree.
This property, and the same property for a normally ordered
square, will be used in choosing the norms.

\subsection{Detection by a single mode}

\begin{lemma}\label{ne}
For each sufficiently large positive integer $N$ there are norms on
$V_n$, $0\le n\le N^2$, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For any fixed homogeneous $v$ there is $c_v$ independent of
$N,n,q$ such that
\[
        \|v(q)|_{V_n}\|\le N^{c_v}
           \quad (0\le n,n-q\le N^2).
\]
\item There are constants $\epsilon>0$ and $c>0$ independent of
$N$ and of the functional $\lambda\in V_N^*$ such that, if
$\|\lambda\|=1$, then for some $a\in E$ and integer $p$,
\begin{equation}\label{eq:large}
      \epsilon\sqrt N\le p\le N,\qquad
      \|\lambda a(-p)|_{V_{N-p}}\|\ge N^{-c}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
If $E$ is empty then $V=\C\vac$ by Lemma~\ref{expansion}, and
there is nothing to prove. Fix $\ell=2$ and choose $\epsilon>0$
with $2|E|\epsilon^2<1$. Let $K=\lfloor\epsilon\sqrt N\rfloor$.
For the modes raising weight by at most $K$ we take discrete
Fourier transforms. We shall estimate a repeated Fourier sum
using a single normally ordered square.

\pstep{1}{We define the norms and bound the errors in reordering modes.}

Fix a basis $\mathcal B$ of $V_0$. Use the following letters of
degree $g(a)$ for $a\in E$,
\begin{equation}\label{eq:letters}
   X_a(\theta)=\sum_{p=1}^{K}e^{ip\theta}a(-p)
       \quad\left(\theta=\frac{2\pi j}{K},\ 0\le j<K\right),
       \qquad a(-p)\quad(p>K).
\end{equation}
Write $\pi^V_n$ for projection to weight $n$. For a constant
$D$ to be chosen below, take the closed absolutely convex hull of
\begin{equation}\label{eq:unitball}
   N^{-Dg(W)}\pi^V_n Wb,\qquad b\in\mathcal B,\quad
           W\text{ a word in the letters of \eqref{eq:letters}},
\end{equation}
as the unit ball on $V_n$. There are only finitely many nonzero
projected words since every letter raises weight by at least one.

These vectors span $V_n$. Indeed apply Lemma~\ref{expansion} to
$v_{-1}\vac$ and commute modes with physical index $q\ge0$ to
the right. The terms from \eqref{eq:shorter} have smaller degree.
At the right end a mode with $q>0$ kills $V_0$, while one with
$q=0$ acts there by a fixed matrix. This proves spanning by
induction on degree, using
\[
      a(-p)=K^{-1}\sum_{\theta}e^{-ip\theta}X_a(\theta)
                     \quad (1\le p\le K)
\]
for the remaining modes. The sum of the absolute coefficients
in this substitution is one.

Allow a word $W$ to contain individual modes of either sign in
addition to \eqref{eq:letters}. For words of degree $O(N^2)$,
with indices of size $O(N^4)$, we claim
\begin{equation}\label{eq:wordcost}
 \|\pi^V_n Wb\|\le N^{Dg(W)}
 \begin{cases}
    N^{-D+c_0},&\text{if some physical index is nonnegative},\\
    1,&\text{otherwise}.
 \end{cases}
\end{equation}
Here $c_0$ is fixed and $D>c_0$. Move the rightmost mode with
nonnegative physical index through the letters to its right.
The term reaching $b$ loses at least one degree. In each
of the other terms just one commutator has been taken. There
are $O(N^2)$ possible positions, and at most $K$ individual modes
to expand at that position. Leave all other Fourier sums intact.
Formula \eqref{eq:shorter} involves a fixed list of states $a_i b'$
with $a,b'\in E$. By Lemma~\ref{expansion} this step costs a
polynomial in $N$ in absolute coefficients, provided the indices
and the levels remain polynomially bounded.

We prove \eqref{eq:wordcost} by induction on degree for all words
arising from a given initial word $W_0$ in the stated range.
Give an individual mode of physical index $q$ gain $-q$ and each
Fourier sum gain $K$. Write $J(W)$ for the maximum of the sums of
gains over all suffixes of $W$, including the empty one. Thus
$J(W)$ bounds every intermediate weight on $b$. Choose $C$ at
least as large as the constant in Lemma~\ref{expansion} for each
of the finitely many states in \eqref{eq:shorter}. We claim that
throughout the induction
\[
 J(W)+C g(W)\le J(W_0)+C g(W_0)=O(N^6).
\]
Indeed, moving a mode of nonpositive gain to the right past
a raising letter cannot increase $J$, nor can replacing a Fourier
sum by one of its modes. For a commutator of gain $s$ every
partial gain in its expansion, measured from the right, is at
most $\max(0,s)+C$ by \eqref{eq:normal}. Hence the replacement
increases $J$ by at most $C$ and decreases the degree by at
least one. A zero mode acting on $b$ also decreases the degree
without increasing $J$.

Discard terms for which no choice of the remaining Fourier
modes keeps all intermediate weights nonnegative. In every
surviving term each individual index is a difference of two
weights in the above range. Thus all indices are $O(N^6)$
throughout. In expanding a commutator we may retain the union
of the index ranges for all possible incoming weights. There
are only $O(N^6)$ such weights, so Lemma~\ref{expansion} still
gives a polynomial bound for the sum of absolute coefficients
at each step, say $N^{c_0}$ with $c_0$ fixed. For a word of
raising modes alone the bound follows from \eqref{eq:unitball}
and Fourier inversion. Otherwise every term after the step
has degree at most $g(W)-1$, so induction gives the bound
$N^{c_0}N^{D(g(W)-1)}$ in \eqref{eq:wordcost}.
The same argument bounds the error of a single adjacent interchange
by $N^{Dg(W)-D+c_0}$, increasing $c_0$ to allow for the expansion
of two Fourier sums in a commutator.

Applying a fixed mode $v(q)$ to \eqref{eq:unitball} amounts to
placing its expansion on the left and projecting to $V_{n-q}$,
since $v(q)\pi^V_n=\pi^V_{n-q}v(q)$. Lemma~\ref{expansion} and
\eqref{eq:wordcost} prove (i).

\pstep{2}{We prove \eqref{eq:large} using a normally ordered square.}

By \eqref{eq:unitball} there is a normalized projected word
on which $|\lambda|$ equals one. If it contains $a(-p)$ with
$p>K$, bring that mode to the left. The total error after
normalization is $O(N^{2-D+c_0})$. The remaining normalized word
projected to $V_{N-p}$ has norm at most one. Thus the resulting
pairing is bounded by $N^{-Dg(a)}\|\lambda a(-p)|_{V_{N-p}}\|$
if $p\le N$, and is zero otherwise.

Suppose all letters are Fourier sums. The length is at least
$N/K>|E|K$, so some $X_a(\theta)$ occurs twice. Move those
two occurrences to the right end. With $h=\wt a$ compare
$X_a(\theta)^2b$ to
\begin{equation}\label{eq:square}
          \sum_{s=2}^{2K}e^{is\theta}(a_{-1}a)(-s)b .
\end{equation}
Expanding the state $a_{-1}a$ first by Lemma~\ref{expansion}
gives degree at most $4h+1<2g(a)$. Thus the contribution
of \eqref{eq:square} with the original normalization is
$O(N^{-D+c_1})$ for a fixed $c_1$.

On the other hand \eqref{eq:normal} expresses \eqref{eq:square}
as a sum over ordered pairs $p+p'=s$ of the two modes
$a(-p),a(-p')$, in the order dictated by normal ordering.
For each $s$ only indices of size at most $s+O(1)$ can
contribute on $b$. Keep every positive pair, including those
whose product vanishes. Terms with $p\le0$ or $p'\le0$ have the
saving in \eqref{eq:wordcost}. For $1\le p,p'\le K$, undoing
the interchanges gives precisely $X_a(\theta)^2b$. In each
remaining positive pair one index exceeds $K$. Bring the
corresponding mode to the far left of the entire word.

There are polynomially many pairs and interchanges, independently
of $D$. If $M_N$ denotes the maximum of
$\|\lambda a(-p)|_{V_{N-p}}\|$ for $a\in E$ and $K<p\le N$,
both cases give $1\le N^{c_2-D}(1+M_N)$ for some fixed $c_2$
and all large $N$. Choose $D>c_2+c_0+2$. This proves (ii).
\end{proof}

\section{Uniform estimates for conformal blocks}\label{sec:rows}

We shall recover the coordinates of a $U$-block from finitely many
of its values. Two parameters will vary in the application, the
number of points and the level of the vector at the origin. For
the latter we need a bound whose logarithm grows at most as
$O(d\log d)$ at level $d$ for fixed points.

Write $U_i(d)$ for the space of weight $\delta_i+d$ in $U_i$, where
$\delta_i$ is the lowest weight. Choose a basis of each $U_i(0)$ and a
finite set $S_i$ of homogeneous vectors containing this basis and
representatives of a basis of $U_i/C_2^U(U_i)$.
These choices are possible by Proposition~\ref{input:reg}.
Fix finite sets $F_i\supseteq S_i$ of homogeneous vectors. Take $q\ge1$
distinct points $z_j$ in $1/4\le |z_j|\le 2$ with labels $i_j$, and fix
a basis vector $w\in U_b(0)$ at the origin. The output module is $U_0=U$.
For $u=(u_1,\ldots,u_q,w,\theta)$ we use the row $B_u(z)$
of \eqref{alg:row} on the fusion basis of $\mathcal T$. Set
\begin{equation}\label{eq:row-data}
 B(z)=(B_u(z))_u,\qquad
 u_j\in F_{i_j},\quad \theta\in\Theta,\qquad
 \eta=\min\bigl(\{1\}\cup\{|z_j-z_k|:j<k\}\bigr),
\end{equation}
where $\Theta$ is the dual basis on $U(0)$, extended by zero on
positive weights. We use maximum norms on coordinates. In estimates,
$P$ denotes a polynomial with nonnegative coefficients and $C_*$ a
constant at least one. They may increase from one estimate to the next
and depend only on the fixed lists and bases, unless otherwise specified.

\begin{proposition}\label{prop:rows}
In the bases obtained by continuation along the paths of
Lemma~\ref{lem:row-paths}, there is a polynomial $P$ such that
\begin{equation}\label{eq:rows}
 e^{-P(q)}\eta^{P(q)}\|v\|_\infty
 \le \|B(z)v\|_\infty
 \le e^{P(q)}\eta^{-P(q)}\|v\|_\infty
\end{equation}
for all $q,z$, all choices of labels and of $w$, and every
column $v$ in these coordinates.
\end{proposition}

We first give two estimates for modes. The first expresses the identity
at level $d$ in terms of maps through level zero. The second controls
the coefficients that occur when we put the modes in a prescribed order.

\subsection{Reduction to the lowest weight space}

Recall that the physical mode $a(n)=a_{\wt a-1+n}$ lowers the level by
$n$. We use $o(a)=a(0)$ for homogeneous $a$ and extend $o$ by linearity.

\begin{lemma}\label{lem:row-resolution}
There is a finite set of homogeneous states in $U$ whose modes give,
on every $U_i(d)$, an identity
\begin{equation}\label{eq:resolution}
 \id_{U_i(d)}=\sum_\nu c_\nu R_\nu E_\nu D_\nu,\qquad
 \sum_\nu |c_\nu|\le (d+2)^{C_*(d+1)} .
\end{equation}
Here $D_\nu:U_i(d)\to U_i(0)$ is a product of modes with nonnegative
physical indices of sum $d$, $R_\nu:U_i(0)\to U_i(d)$ is a product
with nonpositive indices of sum $-d$, and $E_\nu$ is a matrix unit on
$U_i(0)$. The combined length of the two products is at most $C_*(d+1)$.
\end{lemma}

\begin{proof}
For homogeneous $a,b$ of weights $h,k$ respectively, put
\[
 a*_s b=\sum_{i'=0}^h\binom h{i'} a_{i'-s}b,\qquad s=1,2 .
\]
These are the two operations in Zhu's construction
\cite[Section~2.1]{Zhu}.
The quotient by the span of the $a*_2 b$ is finite dimensional.
Indeed, $a*_2 b-a_{-2}b$ has weights less than $h+k+1$, so induction
on weight reduces the assertion to $C_2$-cofiniteness.
Define $b_0=\vac$ and $b_{r+1}=\omega_U *_1 b_r$ by linearity.
There is a monic polynomial $p(X)=\sum_r p_r X^r$ such that
$\sum_r p_r b_r$ is a fixed finite sum of products $a*_2 b$.

To apply this relation above the lowest weight we keep the terms
which vanish on $U_i(0)$. With $n=i'-s$ the iterate formula gives
\begin{align*}
 &o(a_n b)\\
 ={}&\sum_{j\ge0}(-1)^j\binom nj
 \bigl(a_{n-j} b_{h+k-n-2+j}
       -(-1)^n b_{h+k-2-j} a_j\bigr).
\end{align*}
In the first product the right factor lowers by $h-1-i'+s+j$.
This is positive except when $(s,i',j)=(1,h,0)$, which gives
$o(a)o(b)$. In the second product the sum over $i'$ vanishes for
$j<h$, since
\[
 \sum_{i'=0}^h(-1)^{i'}\binom h{i'}\binom{i'-s}j=0
 \qquad(0\le j<h)
\]
is an $h$th difference of a polynomial of degree $j$.
For $j\ge h$ the right factor lowers by $j+1-h>0$, also when $h=0$.

Thus $o(a*_2 b)$ and $o(a*_1 b)-o(a)o(b)$ are sums of products
$x(-t)y(t)$ with $1\le t\le d$ on level $d$.
For fixed $a,b$ the sum of the absolute coefficients is polynomially
bounded in $d+2$, since $n$ is bounded and $j\le d+O(1)$.
Applying this calculation successively to the $b_r$, we obtain
\begin{equation}\label{eq:row-step}
 p(\delta_i+d)\id_{U_i(d)}
   =\sum_{x,y,t} c_{x,y,t}(i,d)x(-t)y(t),\qquad
 \sum_{x,y,t}|c_{x,y,t}(i,d)|\le (d+2)^{C_*}.
\end{equation}
Indeed, each additional left factor $o(\omega_U)$ acts on the
output by $\delta_i+d$, and there are only finitely many fixed states
in the relation. For $d$ sufficiently large, $|p(\delta_i+d)|\ge1$
for every $i$. Divide \eqref{eq:row-step} by this scalar and insert
the identity at level $d-t$ between the two modes.

It remains to start the recursion at finitely many levels.
In a product of arbitrary modes one may put raising modes on the left,
zero modes in the middle and lowering modes on the right, since a
commutator is a sum of single modes of the same total shift.
Every nonzero vector in $U_i(d)$ generates $U_i$ by simplicity.
Projecting its orbit to level zero after this reordering shows that
the maps $D_\nu$ of the indicated form have zero common kernel.
Indeed any term with a raising mode on the left has zero projection.
By the same reordering, the images of $U_i(0)$ under the $R_\nu$ span
$U_i(d)$. Finite dimensionality now gives a finite spanning set of
vectors $R_\nu e$ and of linear forms $e^*D_\mu$ with $e,e^*$ in the
top basis and its dual. Their products span the endomorphisms,
giving \eqref{eq:resolution} at these levels with fixed coefficients.
Include the states used here in the finite set. There are at most
$d$ recursive steps, each adding two modes and multiplying the
bound for the absolute sum by at most $(d+2)^{C_*}$.
\end{proof}

\subsection{Estimates for products of modes}

Choose a finite homogeneous set $\mathcal A$ in $U$ containing the
states of Lemma~\ref{lem:row-resolution} and representatives spanning
$U/C_2(U)$. Fix an integer $\ell\ge2$ larger than all their weights.
In the products
\begin{equation}\label{eq:row-words}
 W=a^1_{-p_1}\cdots a^r_{-p_r}s,\quad
 s\in S_i,\quad a^j\in\mathcal A,\quad
 p_j\ge1,\quad \wt a^j+p_j-1>0 ,
\end{equation}
the last inequality excludes $p_j=1$ for a state of weight zero.
For a homogeneous vector $s\in S_i$ of level $d_s$ put
\[
 g(W)=(\ell+1)d_s+\sum_j \kappa(a^j),\qquad
 \kappa(a)=\ell\wt a+1.
\]
Here $\kappa(a)$ counts the contribution of a mode, including in products
with arbitrary indices. Each $W$ of level $d$ in \eqref{eq:row-words}
satisfies $g(W)\le(\ell+1)d$.

\begin{lemma}\label{lem:row-sort}
The vectors \eqref{eq:row-words} span $U_i$. There are fixed $C_*,K$
such that, for $H\ge2$ and $L=(C_*H)^K$, one has an expansion
\begin{equation}\label{eq:row-sort}
 a_m W=\sum_\nu c_\nu W_\nu,\qquad
 \sum_\nu |c_\nu| L^{g(W_\nu)}
       \le 2 L^{\kappa(a)+g(W)}
\end{equation}
in such vectors whenever $a\in\mathcal A$ and the input and output
levels are between $0$ and $H$.
\end{lemma}

\begin{proof}
First move the modes allowed in \eqref{eq:row-words} to the left.
In a commutator
\[
 [a_m,b_n]=\sum_{j\ge0}\binom mj (a_j b)_{m+n-j}
\]
expand the modes on the right by Lemma~\ref{expansion} for $U$.
The total degree of the replacing modes is at most
$\ell(\wt a+\wt b-1)+1<\kappa(a)+\kappa(b)$.
Thus induction on degree and then on the number of inverted pairs
justifies the reordering. To prove spanning, it suffices by the choice
of $S_i$ to treat $a_{-2}v$ with $a\in U$ homogeneous.
By Lemma~\ref{expansion} and the degree decrease just proved, the sum
of the weights of the states after reordering is at most $\wt a$.
Modes excluded from \eqref{eq:row-words} increase level by at most
the weight of the state. Since $a_{-2}$ increases it by $\wt a+1$,
each surviving term begins with an allowed mode. Removing this mode
reduces the level, proving spanning by induction.

For the estimate, move the rightmost excluded mode through the allowed
modes to its right. Use the sum of the commutators at the successive
positions and the term acting directly on $s$.
In the latter term only finitely many indices act nontrivially on
the fixed lists. Expand $a_m s$ once and for all by spanning.
For $m\ge0$ and $h=\wt a$, the decrease in degree is at least
\[
 \kappa(a)-(\ell+1)(h-1-m)=\ell+2-h+(\ell+1)m\ge1 .
\]
For $(h,m)=(0,-1)$ it is one or more.

Here are the bounds on indices in this procedure. Initially the length,
the degree and the maximum intermediate level are $O(H)$.
Moving an excluded mode to the right past an allowed one cannot
increase the maximum level. In fact the allowed mode strictly raises,
and the new intermediate level lies below the output of the pair.
At a commutator the endpoints of the pair are unchanged.
Lemma~\ref{expansion} increases the maximum by at most a fixed constant
for the finite list of states $a_j b$. Terms passing through a negative
level vanish. There are $O(H)$ decreases in degree, so all intermediate
levels, and hence the indices, are $O(H)$. At each decrease the number
of possible positions, the binomial coefficients for bounded $j$, and
the absolute sums in Lemma~\ref{expansion} are polynomially bounded.
Consequently the total absolute coefficient at a degree decrease of
$j\ge1$ from the initial product is at most $(C_*H)^{C_*j}$,
by summing over at most $j$ successive operations.
The term of unchanged degree, if present, has coefficient one.
Taking $K$ large enough that $\sum_{j\ge1}(C_*H)^{(C_*-K)j}\le1$
proves \eqref{eq:row-sort}.
\end{proof}

\subsection{Ward identities and continuation}

For a column $v$ with constant coordinates along a path of continuation
write $f_\theta(u_1,\ldots,u_q;z)=B_u(z)v$, keeping $w$ fixed as in
\eqref{eq:row-data}. Allow arbitrary homogeneous moving vectors.
For a tuple $\mathbf W$ of products \eqref{eq:row-words} write
$g(\mathbf W)$ and $d(\mathbf W)$ for the sums of their degrees and
levels. Choose $H\ge q+2$ at least as large as every total level
of tuples from the $S_i$. With $L$ as in Lemma~\ref{lem:row-sort} put
\begin{equation}\label{eq:row-max}
 R=\frac{C_* H^2}{\eta},\qquad
 \mathcal M_H(z)=\max_{\theta\in\Theta,\ s_j\in S_{i_j}}
 \frac{|f_\theta(\mathbf s;z)|}{L^{g(\mathbf s)} R^{d(\mathbf s)}} .
\end{equation}

\begin{lemma}\label{lem:row-ward}
For $C_*$ sufficiently large in \eqref{eq:row-max} and
$d(\mathbf W)\le H$ one has
\begin{equation}\label{eq:row-ward}
 |f_\theta(\mathbf W;z)|
     \le L^{g(\mathbf W)} R^{d(\mathbf W)}\mathcal M_H(z).
\end{equation}
For $H=C_0(q+2)$ with a sufficiently large fixed $C_0$, and any
piecewise smooth path $\gamma$ of distinct points in the annulus,
\begin{equation}\label{eq:transport}
 \mathcal M_H(z_{\rm end})\le \mathcal M_H(z_{\rm start})
 \exp\left(P(q)\int_\gamma\frac{\max_j |dz_j|}{\eta}\right).
\end{equation}
\end{lemma}

\begin{proof}
Insert a field $Y(a,\zeta)$ with $a\in\mathcal A$ of weight $h$.
For a rational function $\phi$ with poles only at the marked points,
let $\phi_{j,k}$ be the coefficient of $(\zeta-z_j)^k$ there,
$\phi_{0,k}$ the coefficient of $\zeta^k$ at zero and
$\phi_{\infty,k}$ that of $\zeta^k$ for large $|\zeta|$.
Suppressing $z$, and displaying $w$ after the moving vectors, we have
\begin{equation}\label{eq:row-res}
 \sum_{j,k}\phi_{j,k} f_\theta(\ldots,a_k u_j,\ldots;w)
 +\sum_k\phi_{0,k} f_\theta(\mathbf u;a_k w)
 =\sum_k\phi_{\infty,k} f_{\theta\circ a_k}(\mathbf u;w).
\end{equation}
Indeed the local series about $z_j$ is obtained by replacing $u_j$
by $Y(a,\zeta-z_j)u_j$, by the intertwining operator Jacobi identity.
The expansions at zero and infinity use the action on $w$ and on the
output respectively. These are Laurent expansions of the same
meromorphic function of $\zeta$ on the sphere. In the product region
they agree by associativity (Proposition~\ref{input:reg}) and locality,
and the inserted $U$ field
has integral powers at every point. Continuation in $z$ preserves the
identity. Taking the residues after multiplication by $\phi$ gives
\eqref{eq:row-res} with finite sums by truncation and the grading.

Suppose $W_j=a_{-p}u_j$. Use \eqref{eq:row-res} with
$\phi(\zeta)=(\zeta/z_j)^h(\zeta-z_j)^{-p}$.
The leading term at $z_j$ gives the desired value. At zero all modes
strictly lower the level of $w$. At infinity the largest power is
$h-p$, so only $p=1$ can contribute, giving
$z_j^{-h}\theta\circ o(a)$ on the output. In this case $h>0$
and the total level has decreased by $h$. The matrix on $\Theta$
is fixed. At $z_j$ the other terms have indices $-p+t$ for
$1\le t\le h$, coefficients $\binom ht z_j^{-t}$, and decrease
the total level by $t$. At $z_l\ne z_j$ the index $k\ge0$ gives
a decrease of $p+k$, with coefficient
\[
 z_j^{-h}\sum_{t=0}^{\min(h,k)}
  \binom ht z_l^{h-t}\binom{-p}{k-t}
              (z_l-z_j)^{-p-k+t}.
\]
Thus the coefficients for a decrease of $e\ge1$ are bounded by
$(C_1/\eta)^e$ for a fixed $C_1$.
When we remove $a_{-p}$ the degree decreases by $\kappa(a)$.
By \eqref{eq:row-sort} the sum weighted by $L^{g}$ increases by at
most $2L^{\kappa(a)}$ when the new mode acts. After division by the
weights in \eqref{eq:row-ward}, induction on total level therefore
gives a factor at most
\[
 \sum_{e\ge1}C_1 q\left(\frac{C_1}{\eta R}\right)^e\le1
\]
on increasing $C_1$ for the output matrices and then choosing $C_*$
in \eqref{eq:row-max}. The tuples with no modes satisfy the bound
by definition.

A derivative in $z_j$ replaces $s_j$ by $L^U(-1)s_j$.
Its fixed expansion by Lemma~\ref{lem:row-sort} raises the level by
one and the degree by at most $\ell+1$, since the original product
has length zero and degree $(\ell+1)d_{s_j}$. Choose $C_0$ to include
these levels. For the derivative of each numerator, divided by its
original weight, \eqref{eq:row-ward} gives a bound
$C_* L^{\ell+1}R\mathcal M_H$.
Along the path $|\dot\eta|\le2\max_j|\dot z_j|$ almost everywhere.
The logarithmic derivative of each denominator is bounded in modulus
by $2H\max_j|\dot z_j|/\eta$. The finite maximum is locally absolutely
continuous, so Gronwall's inequality gives \eqref{eq:transport},
also when the initial value vanishes.
\end{proof}

For use with \eqref{eq:transport} set
$M(z)=\max_{\mathbf s,\theta}|f_\theta(\mathbf s;z)|$ over the
same lists as in \eqref{eq:row-max}. For $H=C_0(q+2)$ we have
\begin{equation}\label{eq:row-comparison}
 \mathcal M_H(z)\le M(z)\le\|B(z)v\|_\infty
            \le e^{P(q)}\eta^{-P(q)}\mathcal M_H(z).
\end{equation}
Indeed \eqref{eq:row-ward} applies to fixed expansions of the vectors
of $F_i$ after increasing $C_0$, with total degree and level $O(q)$.
The same argument works for any fixed finite enlargement of the lists.

\begin{lemma}\label{lem:row-paths}
Start with the product basis at the positive real points
$x_j=1+(q+1-j)/(2q)$, in decreasing radial order.
There are paths to the configurations \eqref{eq:row-data} for which
\begin{equation}\label{eq:row-path}
 \int_\gamma\frac{\max_j|dz_j|}{\eta}
     \le C_* q(1+\log(q+1)+|\log\eta(z)|).
\end{equation}
The resulting bases, ordered by argument as below, may be changed
by any polynomially bounded number of elementary braidings,
associativity isomorphisms and turns of the innermost point about zero.
Both change of basis matrices have norm at most $e^{P(q)}$, where
$P$ may depend on the polynomial bound.
\end{lemma}
\begin{proof}
Choose a cut in an angular gap and lift the arguments to an interval
of length $2\pi$, ordering equal arguments by decreasing radius.
Assign the labels in this order at the $x_j$. Rotate the ray to the
first argument by at most one turn. Spread the points linearly in angle
to equal angular spacing, interpolate their radii to the prescribed
radii, and finally interpolate the arguments to their prescribed values.
On the first two angular motions and the radial motion the separation
is at least $c/q$ for an absolute $c>0$, by the radial gaps or the
equal spacing. On the last segment let $t$ run from zero at the
target to one at equal spacing. Both directed gaps for each pair are
linear in $t$. For $t\le1/2$ their minimum is at least half its
initial value and at least $2\pi t/q$. The radial differences are fixed.
Using
\[
 |r e^{i\alpha}-r'e^{i\beta}|^2
  =(r-r')^2+4rr'\sin^2((\alpha-\beta)/2)
\]
gives separation at least $c\max(\eta(z),t/q)$ up to $t=1/2$
and $c/q$ thereafter, decreasing $c$ if necessary. Speeds are bounded
on each unit parameter interval. Integration proves \eqref{eq:row-path}.

For fixed angular order the radii and lifted arguments range over a
convex set when the inequalities in angle are strict. One can therefore
deform a path between successive exchanges within this set.
At an exchange of neighbors the radial order specifies the direction
of the braid. To pass the cut, move the point to the innermost position
by adjacent exchanges, turn it about zero and undo the exchanges in
the new order. This takes $O(q)$ exchanges. Equivalently one may draw
the paths on the cylinder of arguments and log radii and separate
simultaneous crossings by small perturbations. A change of cut passes
at most $q$ points. Any binary tree can be made right associated by
$O(q^2)$ rotations, by moving the first leaf to the left of the root
and proceeding on the remaining leaves. By
Proposition~\ref{bl:continuation}, each local matrix and its inverse
are direct sums, up to permutations, of matrices from a fixed finite
set. Thus their norms multiply to at most $e^{P(q)}$ for the stated
number of operations.
\end{proof}

\subsection{Expansion at two points}

We need only finitely many coefficients of each expansion, but the
number required increases with $q$. We give a bound for these
coefficients before estimating the remainder.

\begin{lemma}\label{lem:row-pair}
Let $\mathcal Y$ be a basis intertwining operator with output $U_m$,
and let $u,u'$ belong to fixed finite homogeneous lists. The coefficient
\[
 c_d=[\xi^{\delta_m+d-\wt u-\wt u'}]\mathcal Y(u,\xi)u'
\]
is a sum of vectors \eqref{eq:row-words} with sum of absolute
coefficients at most $e^{P(d+1)}$.
\end{lemma}
\begin{proof}
Apply \eqref{eq:resolution} to $c_d$. In computing $D_\nu c_d$ we
can put $\xi=1$ after projection to the top, since only the indicated
power contributes. Commute the modes successively through $\mathcal Y$
using
\begin{equation}\label{eq:row-comm}
 a_l\mathcal Y(u,\xi)-\mathcal Y(u,\xi)a_l
    =\sum_{j\ge0}\binom lj \xi^{l-j}\mathcal Y(a_j u,\xi).
\end{equation}
Each mode on $u'$ lowers level or preserves it. Each action on $u$
increases level by at most $\wt a-1$. Thus all levels and indices
in nonzero terms are $O(d+1)$, and there are $O(d+1)$ successive
applications. With $H=C_*(d+2)$, \eqref{eq:row-sort} and
$|\binom lj|\le 2^{|l|+j}$ give an absolute sum at most
$e^{P(d+1)}$ for the resulting pairs of products \eqref{eq:row-words}.

To bound their matrix coefficients against the dual top basis of
$U_m$, apply the residue identity \eqref{eq:row-res} at the two
finite points $0,1$. Its proof allows any output module and arbitrary
inputs there. For an initial factor $a_{-p}$ at $x=0$ or $1$ use
$\phi(\zeta)=(\zeta-x)^{-p}$. At infinity the largest exponent
$-p$ is strictly less than $\wt a-1$ by \eqref{eq:row-words}.
At the other point the coefficient of index $k\ge0$ is bounded by
$2^{p+k}$ and the total level decreases by $p+k$.
After \eqref{eq:row-sort} the absolute sum at each step is at most
$e^{P(H)}$, since the degrees are $O(H)$.
At most $O(H)$ steps reduce to fixed matrix coefficients on the
$S_i$. Finally apply $R_\nu$ to a top basis vector using
\eqref{eq:row-sort} at most $C_*(d+1)$ times through levels at most
$d$. Multiplication by the absolute sum in \eqref{eq:resolution}
preserves the stated bound.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:rows}]
It suffices by \eqref{eq:transport}, \eqref{eq:row-comparison}
and Lemma~\ref{lem:row-paths} to prove
\begin{equation}\label{eq:row-reference}
 A_q^{-1}\|v\|_\infty\le M(x)\le A_q\|v\|_\infty,
 \qquad A_q\le e^{P(q)}.
\end{equation}
For $q=1$, a nonzero column defines a nonzero intertwining operator
$\mathcal Y$ with output $U$. Suppose its top projection on
$\mathcal Y(u,z)w$ vanishes for all homogeneous $u$ at $z=x_1$.
It then vanishes identically by homogeneity. The subspace of inputs
$w'$ giving this identical vanishing for all $u$ is stable under
raising and zero modes by \eqref{eq:row-comm}, since these modes
at the output either have zero top projection or act on the top.
By simplicity and the reordering in Lemma~\ref{lem:row-resolution},
$w$ generates the module by these modes. The coefficient span of
$\mathcal Y$ would therefore have zero top projection, contrary to
Lemma~\ref{alg:span}. By \eqref{eq:row-ward} some evaluation on
$S_{i_1}$ is nonzero. Finite dimensionality and the finite choices of
labels and $w$ give \eqref{eq:row-reference} for $q=1$.

For $q\ge2$ set $z_1=x_2+\xi$ and keep $z_j=x_j$ for $j\ge2$.
Use a basis first combining the outermost two points, with the
remaining tree right associated. Take $r=1/(8q)$ and a common
denominator $p$ of the conformal weights, independent of $q$ by
Proposition~\ref{input:reg}. On the ray from $x_1-x_2$ to $r/2$
and on up to $p$ turns at any radius between $r/2$ and $r$,
all separations are at least $r/2$. Hence $M$ at any two of these
positions for the same continued block differs by at most a factor
$e^{P(q)}$ in either direction, by \eqref{eq:transport} and
\eqref{eq:row-comparison}. Linear interpolation of $x_2,\ldots,x_q$
to the reference points for $q-1$ also has this bound.

\pstep{1}{We prove the lower bound in \eqref{eq:row-reference}.}
Write $v_{m,\alpha}$ for the subcolumn with prescribed first
intertwiner $\mathcal Y^m_{i_1 i_2,\alpha}$. For $s\in S_m$ of weight
$\lambda$, choose homogeneous pairs $(u_\nu,u'_\nu)$ and numbers
$c_\nu$ such that, with $\sigma_\nu=\wt u_\nu+\wt u'_\nu$,
\[
 [\xi^\lambda]\sum_\nu c_\nu \xi^{\sigma_\nu}
 \bigl(\mathcal Y^k_{i_1 i_2,\beta}(u_\nu,\xi)u'_\nu\bigr)_{k,\beta}
       =(\delta_{k,m}\delta_{\beta,\alpha}s)_{k,\beta}.
\]
Here the right side denotes $s$ in the specified copy and zero
elsewhere. This is possible by Lemma~\ref{alg:span}, by taking the
component of weight $\lambda$ in the spanning assertion. The lists
of pairs are fixed independently of $q$. Let $f_\nu(\xi)$ denote the
value on this pair, with all other inputs in their $S_i$ and with
$\theta\in\Theta$. By associativity as in
Proposition~\ref{bl:continuation}, the corresponding value for
$v_{m,\alpha}$ on $s$ and the remaining inputs is
\[
 \frac1{2\pi i p}\int_{|\xi|=r\ (p\ \mathrm{turns})}
   \xi^{-\lambda}\sum_\nu c_\nu \xi^{\sigma_\nu} f_\nu(\xi)
        \frac{d\xi}{\xi}.
\]
The local series converge on this circle on the root cover since
$r<x_2$ and $r$ is smaller than the distance to every other point.
The fixed powers contribute at most a polynomial in $q$.
By \eqref{eq:row-comparison} with the enlarged lists the integral is
bounded by $e^{P(q)}M(x)$. Applying the induction hypothesis after
the radial interpolation gives
$\|v_{m,\alpha}\|_\infty\le A_{q-1}e^{P(q)}M(x)$.
This suffices by the change of basis bound in Lemma~\ref{lem:row-paths}.

\pstep{2}{We prove the upper bound in \eqref{eq:row-reference}.}
Take a single basis vector in the new basis. For $\rho=r,r/2$
let $M_\rho$ be the maximum of $M$ over $p$ turns on $|\xi|=\rho$.
By \eqref{eq:transport} and \eqref{eq:row-comparison},
$M_r\le e^{P_0(q)} M_{r/2}$.
Each evaluation in this maximum has the expansion
\[
 f(\xi)=\xi^\gamma\sum_{d\ge0} a_d\xi^d,\qquad
 \gamma=\delta_m-\wt s_1-\wt s_2 ,
\]
where $m$ is the intermediate label and $s_j\in S_{i_j}$.
Thus $\gamma$ ranges over a fixed finite set.
The coefficient $a_d$ is the reduced evaluation with the vector
$c_d$ of Lemma~\ref{lem:row-pair} at $x_2$. For $0\le d\le J$,
use that lemma and \eqref{eq:row-ward} with $H=C_*(q+J+2)$.
The total degree is at most $(\ell+1)H$, the reduced separation is
at least $1/(2q)$, and $\mathcal M_H$ is bounded by the unweighted
maximum on the reduced lists. By induction and radial interpolation,
\[
 |a_d|\le A_{q-1}e^{P(q+J+2)}\qquad(0\le d\le J).
\]
For the remaining coefficients Cauchy's estimate gives
$|a_d|\le r^{-d-\gamma}M_r$. Hence
\[
 M_{r/2}\le A_{q-1}e^{P(q+J+2)}+C_*2^{-J}M_r .
\]
The polynomial $P_0$ is independent of $J$ because transport between
the circles uses only the original lists. Choose $J$ polynomially
bounded in $q$ with $C_*2^{-J}e^{P_0(q)}\le1/2$.
It follows that $M_r\le A_{q-1}e^{P(q)}$.
Return to $x$ and use Lemma~\ref{lem:row-paths}. Since there are
at most $C_*^q$ basis vectors by finiteness of the fusion rules,
the same bound with an increased polynomial holds on the unit ball.
We may therefore take $A_q=A_{q-1}e^{P_1(q)}$ for a single fixed
polynomial $P_1$ in both steps. Summing $P_1$ proves
\eqref{eq:row-reference} and hence the proposition.
\end{proof}

\subsection{An arbitrary level at the origin}

The next estimate permits us to apply modes to a vector of $V$ before
taking its component in a specified $U$-module.

\begin{lemma}\label{highrows}
Keep the moving vectors and $\theta$ as in \eqref{eq:row-data}.
For $w'\in U_b(d)$ let $B_u(z;w')$ denote the row with $w'$ in
place of $w$. In the bases of Proposition~\ref{prop:rows} there
are rows $\rho_\nu(z)$ such that
\begin{align}
 B_u(z;w')&=\sum_\nu \rho_\nu(z)\,\lambda_\nu(D_\nu w'),
       \label{eq:row-high}\\
 \sum_\nu\|\rho_\nu(z)\|_\infty
 &\le e^{P(q)}\eta^{-P(q)}
 \left(\frac{C_*(q+d+2)}{\eta}\right)^{C_*(q+d+1)} .
 \label{eq:row-high-bound}
\end{align}
Here $\lambda_\nu$ are top coordinate functionals and $D_\nu$
are as in \eqref{eq:resolution}. In particular $P$ is independent
of $d$ and $C_*$ is independent of $q,d$.
\end{lemma}
\begin{proof}
Insert \eqref{eq:resolution} and write $E_\nu=e_\nu\lambda_\nu$.
It remains to estimate $c_\nu B_u(z;R_\nu e_\nu)$.
Commute the modes in $R_\nu$ to the left using \eqref{eq:row-comm}.
Each mode either reaches the output, where it vanishes if it raises
and acts by a fixed matrix otherwise, or contributes a term
$\binom lj z_i^{l-j}$ with $a_j$ acting at a moving point $z_i$.
Here $l$ is the ordinary index of the mode being moved. The sum
of $|l|$ over the product is $O(d+1)$ by the sign and sum of the
physical indices. Since each action changes a moving level by
$\wt a-1-j$, the intermediate total levels and the sum of the $j$
are $O(q+d+1)$. Thus the powers of the $z_i$ and the binomial
coefficients together are bounded by $C_*^{q+d+1}$.

Take $H=C_*(q+d+2)$ large enough for these levels. There are at
most $1+qH$ choices per mode after increasing $C_*$, including
the possibility of reaching the output. The initial vectors have
fixed expansions, so their absolute sum weighted by $L^g$ is at
most $(C_*H)^{C_*q}$. By \eqref{eq:row-sort} the $O(d+1)$ actions
multiply this by at most $(C_*H)^{C_*(d+1)}$. Now
\eqref{eq:row-ward} contributes at most $R^H$ times the maximum
over the $S_i$ with a top basis vector at zero.
Proposition~\ref{prop:rows} bounds this last maximum for each
basis block by $e^{P(q)}\eta^{-P(q)}$.
Multiplying these bounds and summing with \eqref{eq:resolution}
gives \eqref{eq:row-high-bound}.
\end{proof}

\section{Maxima of matrix coefficients}\label{sec:max}

We return to the inclusion of Theorem~\ref{main}, with $U$
replaced as in Proposition~\ref{extension}. Assume from now on
that $R_C$ is infinite-dimensional. Since $C_2(C)$ is graded and
$C$ has finite-dimensional weight spaces, we may choose arbitrarily
large $N$ and a nonzero $\Omega\in C[N]^*$ annihilating
$C_2(C)\cap C[N]$. We explain how to use this one functional
both on the multiplicity spaces and on $V$.

\subsection{The choice of fields and functionals}

On $V_n$, $0\le n\le N^2$, use the norms of Lemma~\ref{ne}.
By \eqref{alg:decomposition} we have a projection from $V_N$ onto
$U(0)\otimes C[N]$. For $\theta$ in the dual basis $\Theta$ of
\eqref{eq:row-data}, compose this projection with
$\theta\otimes\Omega$ and denote the resulting functional by
$\Omega_\theta$. Normalize $\Omega$ by
\[
                       \max_{\theta\in\Theta}\|\Omega_\theta\|=1 .
\]
Thus the functional used to evaluate the column \eqref{bl:column}
is independent of the choice of row. This will be important when
$\dim U(0)>1$.

For each $i\in S$ choose a finite list of homogeneous vectors in
$W_i$. Include the vacuum for $i=0$ and all the vectors needed in
\eqref{iso}, fixing one nonzero $y_i$ for each $i$. Decompose every
$a\in E$ from Lemma~\ref{ne} into a finite sum of homogeneous simple
tensors $u\otimes x$ using \eqref{alg:decomposition}. Include each
$x$ in the appropriate list and each $u$ in $F_i$ from
\eqref{eq:row-data}. We allow all pairs from the two lists with
the same label. These choices are independent of $N$.

Choose a positive integer $b_0$ strictly greater than every pole
order between fields from these pairs. For $a_j=u_j\otimes x_j$
in our lists and $v\in V_n$ set
\begin{equation}\label{eq:ordinary}
 \begin{aligned}
 \Delta_q(z)&=\prod_{1\le j<k\le q}(z_j-z_k),\\
 F_v(z)&=\Delta_q(z)^{b_0}
     \Omega_\theta\big(\pi^V_N Y_V(a_1,z_1)\cdots Y_V(a_q,z_q)v\big).
 \end{aligned}
\end{equation}
Here $\pi^V_N$ projects to $V_N$ and the product is continued from
radial order. We suppress the dependence on the fields and $\theta$.
For $q=0$ the product is the identity. By locality $F_v$ is a
Laurent polynomial. Its degree under simultaneous dilation is
\begin{equation}\label{eq:homdeg}
       N-n-\sum_j\wt a_j+b_0\binom q2=N-n+O((q+1)^2).
\end{equation}

Put $Q=\lfloor(\log N)^6\rfloor$. In the remainder of the proof
$E_N$ denotes a nonnegative bound of the form
$C_*(1+\log N)^{C_*}$, uniform in $q\le Q$, the labels and the
unit vectors under consideration. The constant may increase in
successive estimates. In particular a sum of at most $Q$ such
bounds with a common exponent is again of this form. We will keep
the dependence on a varying input level $d$ separate.

\begin{lemma}\label{circle}
For $0\le n\le N^{3/2}$, $\|v\|\le1$ and $q\le Q$,
\[
                   \sup_{|z_j|=1}|F_v(z)|\le e^{E_N}.
\]
The same bound holds for the norm of the polynomial with values
in $V_{n'}$ obtained by replacing $\Omega_\theta\pi^V_N$ with
$\pi^V_{n'}$ in \eqref{eq:ordinary}, for $0\le n'\le N^{3/2}$.
\end{lemma}
\begin{proof}
Place the $j$th field innermost. Its smallest possible exponent
is at least $-n-\wt a_j$, since its output has nonnegative weight.
The polynomial factor introduces only nonnegative exponents.
Together with \eqref{eq:homdeg} at output $n'$ this bounds every
exponent in absolute value by $O((q+1)(n+n'+q+1))$. There are
at most $\exp(O((q+1)\log N))$ monomials in this range.
The sum of the absolute coefficients of the polynomial factor
is at most $2^{b_0\binom q2}$. For each monomial of that factor
and each prescribed output monomial the indices in the product
of fields are determined. Every intermediate weight is at most
$O((q+1)^2(n+n'+q+1))\le N^2$ for large $N$. Lemma~\ref{ne}(i)
bounds the norm of the product by $N^{O(q)}$. This proves the
vector estimate, and applying $\Omega_\theta$ proves the first.
\end{proof}

\begin{definition}\label{maxima}
For $0\le m\le Q$ and $t\ge0$ let
\[
 B_m(t)=\max\{\,t(N-n)+\log|F_v(z)|\,\}
\]
where the maximum runs over $0\le q\le m$, all allowed fields,
$\theta\in\Theta$, $|z_j|=1$, $0\le n\le2N$ and $\|v\|=1$
in $V_n$. Put $\log 0=-\infty$. We call $N-n$ the \term{slope}
of the corresponding affine function.
\end{definition}

For fixed $N$ there are finitely many slopes, so each $B_m$
is convex and piecewise affine. We have $B_0(t)=0$. Write
$T=A_0\log N$, where $A_0\ge1$ will be fixed in the proof of
Lemma~\ref{comparison}. For $1\le m\le Q$ and $T\le t\le4T$,
\begin{equation}\label{eq:upperlower}
 N^{1/3}\le B_1(t)\le B_m(t)\le tN+E_N,\qquad B_m(0)\le E_N .
\end{equation}
Indeed Lemma~\ref{circle} gives the upper bounds. For an extension
$\Omega_\theta$ of norm one apply \eqref{eq:large} at input
weight $n=N-p$. One of the finitely many simple tensors in the
chosen expansion of $a$ gives an absolute value at least
$N^{-O(1)}$ at $z_1=1$. The resulting lower bound is
$t\epsilon\sqrt N-O(\log N)$. Thus every slope attaining
$B_m(t)$ in this interval is positive.

\subsection{Comparison at fixed positions}

We use maximum norms on columns in the bases of Proposition~\ref{prop:rows}.
A norm on the multiplicity input also has to be specified.
For $b\in S$ choose a basis vector $e_b\in U_b(0)$, taking
$e_0$ dual to a $\theta$ with $\|\Omega_\theta\|=1$. Let
\[
 p_b: V_n\longrightarrow W_b[n-\delta_b]
\]
be projection to its coordinate in \eqref{alg:decomposition}.
Use the quotient norm for $p_b$. In particular a unit vector in
the target has a lift of norm one, by finite dimensionality.
Every other top coordinate of this type has operator norm
$N^{O(1)}$ into the same space. Indeed zero modes on the top act
by the full matrix algebra by simplicity of the Zhu module
\cite[Section~2]{Zhu}. Compose a fixed matrix unit with $p_b$
and use Lemma~\ref{ne}(i). A zero mode preserves every level
of each type.

\begin{lemma}\label{comparison}
Fix $q\le Q$, the multiplicity insertions $x_1,\ldots,x_q$ and
points satisfying
\[
           1/4\le |z_j|\le 2,\qquad |z_j-z_k|\ge N^{-12}
                        \quad(j\ne k).
\]
Let $M$ be the maximum of $e^{t(N-n)}|F_v(z)|$ over the remaining
data in Definition~\ref{maxima} at these points. Put
\begin{equation}\label{eq:colmax}
 P=\max_{b,h,w}e^{t(N-h-\delta_b)}
           |\Delta_q(z)|^{b_0}\|\Psi(z;w,\Omega)\|_\infty ,
\end{equation}
where $\Psi$ is the column \eqref{bl:column} with input
$w\in W_b[h]$, $\|w\|=1$, output $\Omega\in C[N]^*$, and
$0\le h+\delta_b\le2N$. For some fixed $A_0$ and
$T=A_0\log N\le t\le4T$,
\begin{equation}\label{eq:comp}
                     e^{-E_N}P\le M\le e^{E_N}P .
\end{equation}
One may also use bases obtained by a number of elementary
exchanges and changes of parentheses bounded by a fixed polynomial
in $q$.
\end{lemma}

\begin{proof}
For $q=0$ both maxima equal one by normalization and the quotient
norm. For $q>0$ first consider an arbitrary unit vector $v\in V_n$.
Its part of type $b$ at level $d$ belongs to
$U_b(d)\otimes W_b[n-\delta_b-d]$. We will use this part
without estimating the norm of the projection onto it.

\pstep{1}{We bound the contribution from level $d$.}

In \eqref{eq:row-high} each $D_\nu$ is a word in $U$-modes of
total lowering $d$ and length $O(d+1)$. Apply the word directly
to $v$ and then take the top coordinate $\lambda_\nu$ of type $b$.
Only level $d$ of that type can contribute. The resulting vector
in $W_b[n-\delta_b-d]$ has norm at most $N^{c(d+1)}$ by
Lemma~\ref{ne}(i) and the top coordinate estimate. Here $c$ is
independent of $q$ since the alphabet of $D_\nu$ is fixed. Its
total weight at the top is $n-d\ge0$. Thus the change of exponential
weight in \eqref{eq:colmax} gives the factor
\[
                       e^{t(N-n)-t(N-n+d)}=e^{-td}.
\]
By \eqref{alg:row} and Proposition~\ref{bl:continuation}, the
ordinary matrix coefficient is the pairing of the row and column.
Using \eqref{eq:row-high-bound} and summing over the finitely many
types gives the following bound for level $d$ in
$e^{t(N-n)}|F_v(z)|$,
\begin{equation}\label{leak}
                  P e^{E_N} N^{c_1 d}e^{-td}.
\end{equation}
Indeed $d\le2N$, $\eta^{-1}\le N^{12}$, the number of fusion
coordinates is at most exponential in $q+1$, and the factors
depending only on $q$ and $\eta^{-1}$ in \eqref{eq:row-high-bound}
are bounded by $e^{E_N}$. This leaves a constant $c_1$ independent
of $q$. Summation for $A_0>c_1+1$ gives the upper bound
in \eqref{eq:comp}.

\pstep{2}{We construct a lift with prescribed components at low levels.}

Assume $P>0$ and choose $b,h,w$ attaining \eqref{eq:colmax}.
Put $n=h+\delta_b$. By \eqref{eq:rows} we can choose moving
$U$-vectors and $\theta$ so that
\[
                 e^{t(N-n)}|F_{e_b\otimes w}(z)|\ge e^{-E_N}P .
\]
We do not have a bound for $\|e_b\otimes w\|$ in $V_n$.
We instead start with $v_0\in V_n$ such that $p_b v_0=w$ and
$\|v_0\|=1$. For an integer $L$ bounded by a fixed power of
$\log N$ we construct $v_L\in V_n$ such that
\begin{equation}\label{eq:lift}
  \|v_L\|\le N^{c_2(L+1)},\qquad
  v_L-e_b\otimes w\in
     \bigoplus_{\substack{i\in S\\d>L}} U_i(d)\otimes W_i[n-\delta_i-d].
\end{equation}

On the sum of all $U_i$ weight spaces of weight $\delta_b$,
prescribe the projection to $\C e_b$ along the other basis
vectors and all the other types. It is realized on these spaces
by a fixed finite sum $J_b$ of words of $U$-modes. To see this,
take a basis of each of the specified spaces. The simultaneous
orbit of their tuple under the associative algebra of modes
spans the direct sum of the corresponding copies of the $U_i$.
Otherwise a nonzero module map from this sum to one simple module
would annihilate the tuple, giving a linear dependence within a
basis. Here each endomorphism of a simple module is scalar by
the finite-dimensional simple top and generation from it. Keeping
only terms of weight shift zero in $J_b$ preserves the prescription.

Let $\mathcal L$ be the set of distinct weights $\delta_i+d$ with
$i\in S$ and $0\le d\le L$, excluding $\delta_b$. Set
\[
   v_L=\left(\prod_{\lambda\in\mathcal L}
     \frac{L^U(0)-\lambda}{\delta_b-\lambda}\right)J_b v_0 .
\]
The nonzero differences in the denominator are bounded away
from zero by Proposition~\ref{input:reg}(ii). The product has
$O(L+1)$ factors, each of norm polynomial in $N$. The fixed word
sum costs a polynomial as well, by Lemma~\ref{ne}(i). This
proves \eqref{eq:lift}.

\pstep{3}{We estimate the contribution from the remaining levels.}

By \eqref{leak} applied to $v_L$ and by \eqref{eq:lift} this
contribution is bounded by
\[
 P e^{E_N}N^{c_2(L+1)}
       \sum_{d>L}N^{-(A_0-c_1)d}.
\]
The constants $c_1,c_2$ are independent of $A_0$ and of the
fixed power of $\log N$ in the choice of $L$. Fix
$A_0>c_1+c_2+3$ and then take $L=\lceil(1+\log N)^p\rceil$,
where $p$ is large enough that $(L+1)\log N$ dominates the
bounds $E_N$ obtained so far. The last display is at most half
the contribution of $e_b\otimes w$. Dividing by $\|v_L\|$ gives
the other bound in \eqref{eq:comp}. The assertion about bases
follows from Lemma~\ref{lem:row-paths}.
\end{proof}

\subsection{Varying the radii}

\begin{lemma}\label{box}
For the data of Definition~\ref{maxima}, now allowing arbitrary
radii in the indicated ranges, we have
\begin{align}
 t(N-n)+\log|F_v(z)|&\le B_m(t)+E_N
                        &&(-t\le\log|z_j|\le0),\label{eq:box1}\\
 t(N-n)+\log|F_v(z)|&\le B_m(t+s)+E_N
                        &&(-t\le\log|z_j|\le s),\label{eq:box2}
\end{align}
where $t,s\ge0$ and $t+s\le4T$.
\end{lemma}
\begin{proof}
By the maximum modulus principle in each annulus it suffices for
\eqref{eq:box1} to put some of the points on the inner boundary and
the others on the unit circle. Write the inner points as $\rho z_j^0$
with $|z_j^0|=1$. Expand in $\rho$, keeping the factors of
$\Delta_q^{b_0}$ within each of the two groups and expanding the
factors between the groups. For each monomial of the latter factors,
of degree $k$ in $\rho$, the power $l$ of $\rho$ determines the
intermediate weight $n'$ between the two groups by \eqref{eq:homdeg},
\[
      l=k+n'-n-\sum_{j\in I}\wt a_j+b_0\binom{|I|}{2},
\]
where $I$ is the inner group. This identity holds first for
separated radii and then coefficientwise for the Laurent polynomials.
The exponent bounds in Lemma~\ref{circle} give
$n'=O((q+1)^2(N+q+1))\le N^{3/2}$ for all powers present in $F_v$.
Only polynomially many powers of $\rho$ need be considered.

By the vector estimate of Lemma~\ref{circle} the product of fields
at the inner points, with its polynomial factor and projected to $V_{n'}$,
has norm at most $e^{E_N}$ at unit radii. At $\rho=e^{-t}$ the
exponential factor becomes
\[
           e^{t(N-n)} e^{-tl}
                 \le e^{E_N} e^{t(N-n')}.
\]
If $n'\le2N$, the last weight is exactly the one in the definition
of $B_m(t)$ for the outer group. If $n'>2N$, it is at most one,
and we use Lemma~\ref{circle} again and $B_m(t)\ge0$. Summing
over the powers and over the cross terms of absolute coefficient
sum at most $2^{b_0 q^2}$ proves \eqref{eq:box1}. Apply it to
$e^{-s}z$ at $t+s$ and use \eqref{eq:homdeg} to get \eqref{eq:box2}.
\end{proof}

\section{Translations and projections onto the unit}\label{sec:motion}

Recall from \eqref{intro:kill} that for $a,v\in C$ the Laurent
polynomial $\Omega Y_C(a,z)v$ has no positive powers of $z$.
We shall need a version of this observation for several groups of
fields moving in different directions.
The use of translations and of auxiliary pairs below was suggested
by Riesen's proof for finite groups \cite[Lemma~3.3 and \S4.3]{Rie}.

\begin{definition}\label{motion:proj}
Let a disc in $\C^\times$ enclose a group of marked points and
no other marked points.
In a basis in which the objects in this disc are tensored first,
the \term{projection onto the unit} retains the summands with
label $0$ on the boundary of the disc.
More precisely, if $X$ is the product inside the disc and
$p_X\in\operatorname{End}(X)$ is the projection onto its
$U$-isotypic summand, the action on a column is
\[
       F\longmapsto F\circ(\cdots\bo p_X\bo\cdots).
\]
For disjoint discs let $P$ denote the product of the projections.
\end{definition}

We specify the discs up to isotopy relative to the marked points.
The projection $p_X$ is natural in $X$ by semisimplicity.
Thus a change of basis inside or outside a disc preserves the
prescription in Definition~\ref{motion:proj}.
By Proposition~\ref{bl:continuation}, moving the discs transports
the projections by conjugation. Suppose a loop returns each disc
to its isotopy class and each marked point to itself. Internal
braids preserve each boundary label, and braiding whole discs
intertwines their projections by naturality. Thus the monodromy
matrix $M$ of the rows preserves both the image and the kernel
of $P$, so $MPM^{-1}=P$. In a flat frame the matrix of $P$
is constant along the path. Since the column has inverse
monodromy, continuation of the pairing gives
\begin{equation}\label{motion:scalar}
 (B_u M)P(M^{-1}\Psi)=B_u(MPM^{-1})\Psi=B_u P\Psi .
\end{equation}
This holds even if $P\Psi$ itself has nontrivial monodromy.

\begin{lemma}\label{motion:inf}
Suppose that $p$ groups of points have coordinates
\begin{equation}\label{motion:clusters}
          z_{cj}=a_c\zeta+\xi_{cj},\qquad 1\le c\le p ,
\end{equation}
where the $a_c$ are distinct and nonzero, and the $\xi_{cj}$
are distinct within each group.
The remaining points are fixed, distinct and nonzero.
For $|\zeta|$ large use disjoint discs of bounded radii about
$a_c\zeta$ containing the respective groups.
Take the output label $0$, the multiplicity functional $\Omega$
and any $\theta\in U(0)^*$.
In a flat frame, with $\tau=1/\zeta$, we have
\begin{equation}\label{motion:orders}
 P\Psi\ \text{holomorphic at }\tau=0,\qquad
 B_u=O\bigl(|\tau|^{(p+1)\delta_*}\bigr),\qquad
 \delta_*=\min_i\delta_i .
\end{equation}
The row estimate is for homogeneous inputs, including the input
at zero, on a finite root cover.
Both assertions hold locally in the parameters, in particular
for offsets holomorphic in $\tau$ with distinct limits in each group.
Only the exponent in the row estimate needs to be uniform in the
inputs.
\end{lemma}

\begin{proof}
One positive turn in $\zeta$ moves the discs around one another
and around the fixed points, with no rotation of their contents.
Regard the fixed points together with zero as group $0$.
The braid is a full rotation of all the points followed by an
inverse full rotation within each of the groups $0,\ldots,p$.
These rotations commute. In a basis fusing each group first,
let $m_c$ be the output label of group $c$. By the powers of the
intertwiners, a full rotation within this group acts on the rows by
$\exp(2\pi i(\delta_{m_c}-\sum_{j\in c}\delta_{i_j}))$,
where the sum includes the input at zero for $c=0$.
Since the total output is $U$, the input weights cancel in the
composite rotation, leaving the scalar
\[
             \exp\left(-2\pi i\sum_{c=0}^{p}\delta_{m_c}\right).
\]
Thus a common denominator of the weights suffices for the root
cover. In particular the monodromy commutes with $P$. On its
image $m_1=\cdots=m_p=0$, so the total output forces $m_0=0$
as well. The scalar is then one.

\pstep{1}{We reduce \eqref{motion:orders} to groups consisting
of single points.}

Fix a pair in a moving group and vary the difference $\xi$ of its
offsets, keeping the second point fixed relative to $a_c\zeta$.
For the row estimate we also permit a pair in the fixed group,
keeping zero fixed if it occurs in the pair.
For small $|\tau|,|\xi|>0$ the two circles of integration are
independent.
In the basis fusing the pair first, the monodromy in $\xi$ has
finite order by Proposition~\ref{bl:continuation}.
If $G$ is an entry of $P\Psi$ or of $B_u$, use
$\tau=\lambda^l$, $\xi=\mu^l$ for a common denominator $l$.
For integers $k,j$ we have
\[
 [\mu^j][\lambda^k]G
  =\frac{1}{(2\pi i)^2}
    \int_{|\mu|=r}\int_{|\lambda|=\rho}
    \frac{G\,d\lambda\,d\mu}{\lambda^{k+1}\mu^{j+1}}
  =[\lambda^k][\mu^j]G .
\]
The integrands are continuous on the product of the circles.
Taking the $\mu$ coefficient first gives a finite sum of entries
with one fewer insertion and homogeneous fused states, by
\eqref{bl:pair} and \eqref{alg:rowpair} for the rows.
For fusion into zero this is the ordinary expansion of the
intertwiner on its input.
The powers of $\xi$ contribute no powers of $\tau$.
The projection on the boundary of the group is unchanged under
the fusion.

Consequently, if the assertion holds after fusion, all Laurent
coefficients in $\mu$ of $[\lambda^k]G$ vanish for $k<0$ in the
column case and $k<l(p+1)\delta_*$ in the row case.
The vanishing extends to all distinct offsets by continuation
of the coefficient integrals.
Indeed a common small $\rho$ works on compact parts of a path
of separated configurations.
After removal of the indicated powers the Cauchy integral on
$|\lambda|=\rho$ gives a holomorphic extension jointly in $\lambda$
and the local parameters.
This proves the induction step, leaving the fixed group intact
in the case of the column.

\pstep{2}{We prove the row estimate in \eqref{motion:orders}.}

For the row with one point per group, including the point at zero,
first put the moving offsets equal to zero.
If the input weights are $h_0,\ldots,h_p$, homogeneity gives
\[
    B_u(a_1\zeta,\ldots,a_p\zeta)
       =\tau^{h_0+\cdots+h_p} B_u(a_1,\ldots,a_p).
\]
Here $\theta$ has weight zero, and $h_j\ge\delta_*$ even for
the states obtained by fusion.
Replacing $a_c$ by $a_c+\tau\xi_{c1}$ gives the result for
arbitrary offsets.

\pstep{3}{We prove the assertion about $P\Psi$ in \eqref{motion:orders}.}

For the column, projection at each moving singleton requires its
label to be $0$.
Assume first that the $|a_c|$ are distinct, the fixed radii are
distinct and the moving offsets vanish.
In radial order the moving fields act last, so they act on $C$
since the output label is $0$.
For $v,c^1,\ldots,c^p\in C$ we claim that
\begin{equation}\label{motion:kill}
    \Omega(c^1_{n_1}\cdots c^p_{n_p}v)=0
          \quad\text{if}\quad \sum_j(-n_j-1)>0 .
\end{equation}
Commute a mode with $n_j\le-2$ to the left.
Its contribution there vanishes since
$(L^C(-1)^{k-2}c)_{-2}=(k-1)!\,c_{-k}$ for $k\ge2$.
Each commutator replaces two indices by $n_i+n_j-r$, $r\ge0$,
increasing the sum in \eqref{motion:kill} by $r+1$.
Induction on the number of modes proves the claim.
In the normally convergent product expansion of
Proposition~\ref{bl:continuation} the sum in \eqref{motion:kill}
is precisely the power of $\zeta$.
Thus there are no negative powers of $\tau$.
Continue the coefficient integrals in the slopes and fixed points
and substitute $a_c+\tau\xi_{c1}$ for $a_c$ as for the rows.
This proves \eqref{motion:orders}.
\end{proof}

\section{Configurations in angular sectors}\label{motion:sectors}

To apply Lemma~\ref{motion:inf} we shall move the points in
each sector together.
We first make room between consecutive sectors.
The change in $\log|F_v|$ must be small since we shall repeat the
argument many times.
Fix
\begin{equation}\label{motion:par}
 R=\lceil\pi\log N\rceil,\quad A=\pi/R,\quad
 \delta=5A^2,\quad u=3A/2,\quad s=2A/5 .
\end{equation}
Take $N$ large enough that $A<10^{-3}$.
Write $\bD(a,r)=\{z\in\C:|z-a|<r\}$.

\subsection{A rotation of some of the points}

\begin{lemma}\label{motion:gap}
Suppose ordinary data with $1\le q\le m\le Q$ attain $B_m(t+s)$
at $z$ on the unit torus, with $2T\le t+s\le3T$.
Let $D=N-n$ be their slope.
There are $R$ angles $\alpha_c$ spaced by $2A$ and points $p_j$
on the unit circle such that
\begin{equation}\label{motion:arcs}
   |\arg p_j-\alpha_c|\le A-\delta/2
   \quad\text{for some }c,\qquad
   |p_j-p_k|\ge N^{-10}\quad(j\ne k),
\end{equation}
where the angular differences are taken modulo $2\pi$.
For $z'_j=e^sp_j$ and an absolute constant $K_0$ we have
\begin{equation}\label{motion:loss}
 tD+\log|F_v(z')|\ge B_m(t+s)-K_0 A^3D-E_N .
\end{equation}
\end{lemma}

\begin{proof}
Let $d_j$ be the derivative of $\log|F_v|$ in $\log|z_j|$ at
the maximum, with the other coordinates fixed.
By \eqref{eq:homdeg} we have $\sum_jd_j=D+O((q+1)^2)$.
Draw $R$ rays of arguments $\theta_c$ spaced by $2A$, and let
$I$ consist of the indices in the arcs $[\theta_c,\theta_c+2\delta]$.
Averaging over a common rotation of the rays gives a choice with
\[
     d_I=\sum_{j\in I}d_j\le\frac{\delta}{A}\sum_jd_j .
\]
Indeed each index belongs to $I$ for a fraction $\delta/A$ of
the rotations, regardless of the sign of $d_j$.

Put $f(w)=F_v((w^{\mathbf{1}_{j\in I}}z_j)_j)/F_v(z)$.
Then $f(1)=1$, and $\log|f|$ is bounded above by zero on
$|w|=1$ and by $E_N$ on $|w|=e^{-1}$, by Lemma~\ref{box}
at $t+s$.
The three circles theorem makes
\[
      H(x,y)=E_Nx-\log|f(e^{-x-iy})|
\]
nonnegative and superharmonic in the right half of the unit disc.
At the origin $H(0,0)=0$ and $H_x(0,0)=E_N+d_I$.

At $x\in(0,1)$ the Poisson kernel on the diameter at $iy$ is
\[
 K(x,y)=\frac{x}{\pi}
      \left(\frac{1}{x^2+y^2}-\frac{1}{1+x^2 y^2}\right).
\]
Indeed the map $w\mapsto w^{-1}-w$ to the right half-plane
has boundary Jacobian $y^{-2}-1$.
By comparison with the Poisson integral of continuous nonnegative
minorants supported on $-2\delta<y<-\delta$, followed by monotone
convergence,
\[
  H(x,0)\ge\int_{\delta}^{2\delta}
         K(x,-\sigma)\bigl(-\log|f(e^{i\sigma})|\bigr)\,d\sigma .
\]
Divide by $x$ and let $x\downarrow0$.
Since $K(x,-\sigma)/x\to(\sigma^{-2}-1)/\pi$, Fatou's lemma gives
\[
 \int_\delta^{2\delta}-\log|f(e^{i\sigma})|\,d\sigma
        \le C_*\delta^2(E_N+d_I).
\]
On a set of length at least $\delta/2$ the loss is therefore at most
$2C_*\delta(E_N+d_I)\le K_0 A^3D+E_N$, by \eqref{motion:par}
and positivity of the attaining slope in \eqref{eq:upperlower}.

At $z$ the pairwise distances are already at least $c_0N^{-4}$.
In fact, as a function of one angle, $F_v$ is a trigonometric
polynomial of degree at most $N^2$ by the power bounds for
\eqref{eq:ordinary}.
Its Fourier coefficients are bounded by $|F_v(z)|$, so the
derivative is bounded by $C_*N^4|F_v(z)|$.
The strict choice of the clearing exponent makes $F_v$ vanish
at a coincidence.
For a pair with just one index in $I$, the rotations through
$\sigma$ giving distance less than $N^{-10}$ have measure
$O(N^{-10})$.
The total excluded length is $O(q^2N^{-10})<\delta/2$.
Choose a remaining $\sigma$ with the required bound and rotate the
points of $I$ through $\sigma$ to obtain the $p_j$.
The arcs $(\theta_c,\theta_c+\delta)$ are now empty since
$4\delta<2A$.
Use their midpoints as boundaries and the intervening midpoints
as the $\alpha_c$.
This gives \eqref{motion:arcs}, and dilation adds
$sD+O(s(q+1)^2)$ to the logarithm, proving \eqref{motion:loss}.
\end{proof}

\subsection{Holomorphic functions on the exterior of the unit disc}

For each nonempty sector add two points $y_c,v_c$ with
\begin{equation}\label{motion:aux}
 y_c\in\bD(y_c^*,0.03A),\qquad
 y_c^*=\exp(i\alpha_c+s-0.9Ae^{-u}),\qquad
 v_c=\exp(i\alpha_c-3A).
\end{equation}
The point $v_c$ will stay fixed.
We want to put $z'_j,y_c$ in one moving disc per sector and to
bring all these points inside the unit circle at the same time.

\begin{lemma}\label{motion:exterior}
For the data of \eqref{motion:arcs} and \eqref{motion:aux},
put $b=u-s=1.1A$ and set
\begin{equation}\label{motion:maps}
 \begin{aligned}
    f_j(\zeta)&=e^{i\alpha_c-b}\zeta\exp(\gamma_j/\zeta),\\
    \gamma_j&=i e^u(\arg p_j-\alpha_c),\qquad
    \gamma_{y_c}=-0.9A+e^u\log(y_c/y_c^*).
 \end{aligned}
\end{equation}
Use the same formula for $f_{y_c}$ with $\gamma_{y_c}$ and the
branch of the logarithm vanishing at one.
At $\zeta=e^u$ the values are $z'_j,y_c$.
On $|\zeta|=1$ all moving radii are in $[e^{-2.1A},1]$.

For every $|\zeta|\ge1$ the moving points in sector $c$ lie in
\begin{equation}\label{motion:discs}
        \bD(e^{i\alpha_c-b}\zeta,e^{-b}\sin A).
\end{equation}
These discs are disjoint and avoid $|z|\le e^{-3A}$.
All pairwise distances, including those to and among the fixed
points, are at least $N^{-12}$.
At infinity the functions have the form \eqref{motion:clusters}
with distinct limiting offsets in each group.
\end{lemma}

\begin{proof}
Substitution gives the values at $e^u$.
By \eqref{motion:arcs} we have
\[
 |\gamma_j|\le e^{1.5A}(A-2.5A^2)\le A-A^2,\qquad
 |\gamma_{y_c}+0.9A|<0.04A .
\]
Hence the radii lie between $e^{-2.1A}|\zeta|$ and
$e^{-0.1A}|\zeta|$, and the angles differ from
$\alpha_c+\arg\zeta$ by at most $A-A^2$.
The disc assertion follows from
\[
 |\zeta|\bigl(e^{(A-A^2)/|\zeta|}-1\bigr)
       \le e^{A-A^2}-1<\sin A,\qquad
 e^{-b}(1-\sin A)>e^{-3A}.
\]
Each disc lies in the open sector of half-angle $A$ about the
corresponding ray.
Points in different moving groups are separated by at least
$c_0 A^2$ and the radial distance to the fixed circle is at
least $c_0 A$ for an absolute $c_0>0$.
The $v_c$ themselves have angular spacing at least $2A$.
In a single group the exponential in \eqref{motion:maps} gives
$|f_i-f_j|\ge c_0|\gamma_i-\gamma_j|$, decreasing $c_0$ if needed.
Use \eqref{motion:arcs} for two original points and
$\Re\gamma_{y_c}<-0.86 A$ for the extra point.
Finally, the slope and the constant term at infinity are
$e^{i\alpha_c-b}$ and $e^{i\alpha_c-b}\gamma_j$, respectively.
\end{proof}

\subsection{Continuation in all the auxiliary variables}

Keep the original points at $z'$.
We shall continue from \eqref{motion:aux} to
$|y_c-v_c|=A/8$ for every $c$.
In each variable use the segment from $y_c^*$ to
$v_c+(A/8)e^{i\alpha_c}$ and then an arc of the circle,
allowing up to $l$ complete turns, where $l$ is a fixed common
denominator of the weights.
Use the open $A/40$-neighbourhood of each path on the continued
sheet.
In these neighbourhoods
\begin{equation}\label{motion:tube}
 e^{-4A}<|y_c|<e^{-0.4A},\qquad
 |\arg y_c-\alpha_c|<A/4,\qquad |y_c-v_c|\ge A/10 .
\end{equation}
Indeed $s-0.9Ae^{-u}<-0.49A$, and the neighbourhood of the
circle lies within $3A/20$ of $v_c$.
These inequalities also give a lower bound $c_0 A$ for
distances between auxiliary points of different sectors and
between auxiliary and original points.

\begin{lemma}\label{motion:transfer}
Let $G$ be a holomorphic vector on the product of the initial
discs in \eqref{motion:aux}, continued along the paths just
described.
Suppose $\log\|G\|\le H_0$ on that product and $\log\|G\|\le H_1$
on the products of the path neighbourhoods, in a fixed flat
frame, where $H_1\ge H_0$.
On the final product of circles, with the stated choices of
branches,
\begin{equation}\label{motion:three}
         \log\|G\|\le \kappa H_0+(1-\kappa)H_1
\end{equation}
for some $0<\kappa<1$ depending only on $l$.
\end{lemma}

\begin{proof}
Parametrize each path with constant speed on $[0,1]$.
In the maximum norm the speed of the product path is bounded by
$C_l A$, independently of the number of factors.
Put $r=A/200$ and divide the interval into $J$ equal parts,
where $J>200C_l$ is fixed.
At each division point the polydisc of radius $4r$ lies in
the continuation region.
If the bound on the polydisc of radius $r$ is $H$, then on
the polydisc of radius $2r$ it is $(H+H_1)/2$ by the three
circles theorem on complex lines through the centre, applied
to the coordinates of $G$ in the maximum norm.
The next polydisc of radius $r$ lies in this last polydisc.
Starting with $H=H_0$ gives \eqref{motion:three} with
$\kappa=2^{-J}$.
\end{proof}

\section{Growth of the maxima}\label{endmain}

Write $D_m(w)$ for the right derivative of the maximum $B_m(w)$
of Definition~\ref{maxima}.
It is the largest slope $N-n$ attained at $w$, since there are
only finitely many input weights.
With the parameters of \eqref{motion:par}, our aim is to prove
\begin{equation}\label{eq:growth}
 B_m(t+s)-K_0 A^3 D_m(t+s)
 \le (1-\kappa)B_{m+2R}(t+s)+\kappa B_{m+2R}(t)+E_N .
\end{equation}
Here $1\le m\le Q-2R$, $2T\le t+s\le3T$, and $\kappa>0$
is independent of $m,t,N$.
The important term on the right is the one at the smaller
parameter $t$.

\subsection{A bound for the projected column}

Use $1\le q\le m$ original points $z'_j=e^s p_j$ with the $p_j$
as in \eqref{motion:arcs} and both auxiliary points of \eqref{motion:aux}
in each nonempty sector.
Write $\Psi^+$ for any column on this enlarged configuration
with the prescribed finite lists of multiplicity insertions,
output $\Omega$ and a unit input in $W_b[h]$ in the quotient norm.
Put $D'=N-h-\delta_b$, with $0\le h+\delta_b\le2N$.
There are $q'\le m+2R$ points in all.
At $\zeta=e^u$ let $P$ be the projection of
Definition~\ref{motion:proj} for the discs \eqref{motion:discs},
and transport it along the paths of \eqref{motion:tube}.

\begin{lemma}\label{motion:bound}
On the product of the circles $|y_c-v_c|=A/8$ on the sheets
of Lemma~\ref{motion:transfer},
\begin{equation}\label{motion:boundeq}
 \begin{aligned}
 &tD'+\log\|\Delta_q(z')^{b_0}P\Psi^+(z',y,v)\|\\
 \le{}&(1-\kappa)B_{m+2R}(t+s)+\kappa B_{m+2R}(t)+E_N .
 \end{aligned}
\end{equation}
Here the norm is in a flat frame obtained by continuing a
fusion basis for the sectors at $y_c=y_c^*$.
\end{lemma}

\begin{proof}
\pstep{1}{We prove \eqref{motion:start} on the initial discs.}

Consider the full configuration $Z(\zeta)$ given by
\eqref{motion:maps} and the fixed $v_c$.
We describe how to represent $P$ in the angular frames of
Section~\ref{sec:rows}.
Each disc \eqref{motion:discs} lies in its own open sector
outside $|z|\le e^{-3A}$.
Inside this simply connected region we may replace its boundary
by a curve surrounding the moving points of that sector, joining
them on the side of larger radius.
Choose the cut between moving sectors.
To put the moving points of each sector next to one another in
angular order, pass them outside the intervening fixed points.
Each inverted pair is exchanged once and different moving groups
do not cross.
Ties can be separated by a small angular perturbation since the
moving points are farther from zero than the fixed ones.
Changing the parentheses then gives a basis in which $P$ is
diagonal with entries zero or one.
Thus Lemma~\ref{lem:row-paths} bounds its norm in the angular
frame by $\exp(E_N)$.

On $|\zeta|=1$ all radii are in $[e^{-t},1]\cap[1/4,2]$
and the separations are at least $N^{-12}$ by
Lemma~\ref{motion:exterior}.
Lemmas~\ref{box} and~\ref{comparison} give
\[
 e^{tD'}|\Delta_{q'}(Z(\zeta))|^{b_0}\|\Psi^+(Z(\zeta))\|
     \le\exp(B_{m+2R}(t)+E_N).
\]
For each row $B_u$ in \eqref{eq:row-data}, including every
choice of output $\theta$ from the fixed basis, consider
\[
 g_u(\zeta)=e^{tD'}\Delta_{q'}(Z(\zeta))^{b_0}
             B_u(Z(\zeta))P\Psi^+(Z(\zeta)).
\]
The same upper bound holds for $|g_u|$ on the circle by
\eqref{eq:rows} and the estimate for $P$.
By Lemma~\ref{motion:exterior} the discs remain disjoint and
avoid the fixed points as we deform a generator of $|\zeta|>1$
to a large circle. There the rotation calculation in the proof
of Lemma~\ref{motion:inf} shows that the monodromy commutes
with the transported projection. Transporting both back gives
$MPM^{-1}=P$ for the original loop. Hence \eqref{motion:scalar}
and the single-valuedness of the polynomial factor show that
$g_u$ is single-valued and holomorphic on $|\zeta|>1$.
By Lemmas~\ref{motion:exterior} and~\ref{motion:inf} the pole
order at infinity is at most
\[
       L=\left\lceil b_0\binom{q'}2+(q'+1)|\delta_*|\right\rceil .
\]
The maximum principle applied to $\zeta^{-L}g_u(\zeta)$ gives
$\log|g_u(e^u)|\le B_{m+2R}(t)+E_N+uL$.
Since $uL\le E_N$, the lower bound in
\eqref{eq:rows} recovers the projected column.
Every factor in $\Delta_{q'}/\Delta_q$ has modulus at least
$N^{-12}$, so division by the extra factors gives
\begin{equation}\label{motion:start}
 tD'+\log\|\Delta_q(z')^{b_0}P\Psi^+(z',y,v)\|
           \le B_{m+2R}(t)+E_N
\end{equation}
throughout the product of the initial discs.

\pstep{2}{We deduce \eqref{motion:boundeq} from \eqref{motion:start}.}

On the path neighbourhoods of \eqref{motion:tube}, the upper
logarithmic radius is now $s$.
The second bound in Lemma~\ref{box} and Lemma~\ref{comparison}
give \eqref{motion:start} with $B_{m+2R}(t+s)$ in place of
$B_{m+2R}(t)$.
To use one flat frame in both estimates, start at the centres
of the initial discs and continue separately in each variable.
These paths represent the simultaneous continuation since the
neighbourhoods for different variables are disjoint.
Each segment and each turn crosses the argument of any other
point a bounded number of times after a small perturbation.
Lemma~\ref{lem:row-paths} therefore allows the changes of frame
at a cost $\exp(E_N)$, with the matrix of $P$ constant in the
continued frame.
Now apply Lemma~\ref{motion:transfer} to
$e^{tD'}\Delta_q(z')^{b_0}P\Psi^+$.
The two bounds are ordered by \eqref{eq:upperlower} and
convexity, giving \eqref{motion:boundeq}.
\end{proof}

\subsection{Recovery of a coefficient}

\begin{proposition}\label{growth}
Inequality \eqref{eq:growth} holds with $K_0$ as in
Lemma~\ref{motion:gap} and $\kappa$ as in Lemma~\ref{motion:transfer}.
\end{proposition}

\begin{proof}
\pstep{1}{We use \eqref{motion:loss} to obtain \eqref{motion:keep}.}

Choose data attaining $B_m(t+s)$ with slope $D_m(t+s)$.
By \eqref{eq:upperlower} at least one point is present.
Apply Lemma~\ref{motion:gap} and then Lemma~\ref{comparison} at
the new points $z'_j=e^sp_j$.
The comparison may change the input to one of weight $h$ in
$W_b$ with $D'=N-h-\delta_b$, but still gives
\begin{equation}\label{motion:keep}
 tD'+\log\|\Delta_q(z')^{b_0}\Psi(z')\|
 \ge B_m(t+s)-K_0 A^3 D_m(t+s)-E_N .
\end{equation}
Use a tree in which the original points of each sector fuse
first, at a cost $\exp(E_N)$ by Lemma~\ref{lem:row-paths}.
Choose a coordinate of maximal modulus.
For each occupied sector let $X_c$ be its product of original
objects and let $j_c\colon U_{i_c}\to X_c$ be the inclusion
dual to the chosen basis projection.
In particular $i_c\in S$ by Theorem~\ref{density}.
The chosen coordinate is a coordinate of
$\Psi(z')\circ((\bo_c j_c)\bo\id_{U_b})$.

\pstep{2}{We apply \eqref{iso} to prove \eqref{motion:extract}.}

In each sector put the states $x_{\nu_c},y_{i_c}$ of \eqref{iso}
at $y_c,v_c$, respectively, and put $a_c'=\wt y_{i_c}$.
Use the order $X_c,U_{i_c^*},U_{i_c}$.
To realize both associations of these three factors, join the
original points along their outer arc and approach $y_c^*$ from
that arc along the central ray.
Join $y_c^*$ to $v_c$ along the inward continuation of the ray.
If needed, deform the junction on the arc slightly to avoid
marked points.
The first tree with $y_c^*$ has a disc neighbourhood in the
sector outside $|z|=e^{-3A}$, isotopic to \eqref{motion:discs}
relative to the marked points.
The inward segment meets this tree only at $y_c^*$.
Thus changing to the association that combines $y_c,v_c$ first
uses the associator, with no winding around another point.
Deleting that pair leaves the original sector tree.

Let $\Psi^+_{\boldsymbol\nu}$ denote the enlarged columns,
$\xi_c=y_c-v_c$ and $\operatorname{CT}_{\xi}$ the simultaneous
constant term.
Take the branches along the radial approaches just described,
using the same logarithms in the powers below as in
\eqref{bl:pair}.
In the associated flat frame we obtain
\begin{equation}\label{motion:extract}
 \begin{aligned}
 &\operatorname{CT}_{\xi}
  \sum_{\boldsymbol\nu}
  \left(\prod_c c_{\nu_c}\xi_c^{\wt x_{\nu_c}+a_c'}\right)
                    P\Psi^+_{\boldsymbol\nu}\\
 ={}&P\left(\Psi(z')\circ
    \left(\left(\bo_c(\id_{X_c}\bo e_{i_c})\right)\bo\id_{U_b}\right)\right).
 \end{aligned}
\end{equation}
Indeed, before projection, \eqref{bl:pair} and \eqref{iso}
select the vacuum at every pair, which acts by the identity.
Negative powers are allowed.
The pair loops commute since the collision discs are disjoint.
Each constant term is the average on $\xi_c=(A/8)e^{i\phi}$
over $l$ turns, starting at $\phi=\alpha_c$.
To see this, shrink the contours into the region of the pair
expansions on the root covers, using \eqref{motion:tube} and
the absence of other points inside each circle.
The matrix of $P$ is constant in the flat frame, so it can be
taken outside all these integrals, even if it does not commute
with continuation through one turn.

\pstep{3}{We use \eqref{alg:triangle} and \eqref{motion:boundeq}
to prove \eqref{eq:growth}.}

To recover our coordinate precompose the right side of
\eqref{motion:extract} in each sector with
\[
 J_c=(j_c\bo\id_{U_{i_c^*}}\bo\id_{U_{i_c}})
                 (b_{i_c}\bo\id_{U_{i_c}})
 \colon U_{i_c}\longrightarrow X_c\bo U_{i_c^*}\bo U_{i_c}.
\]
Its first two factors come from the tensor unit, so that
\[
 (p_{X_c\bo U_{i_c^*}}\bo\id_{U_{i_c}})J_c=J_c,\qquad
 (\id_{X_c}\bo e_{i_c})J_c=j_c
\]
by Definition~\ref{motion:proj} and \eqref{alg:triangle}.
Thus the projection drops out of the precomposition.

The maps just used have norm at most $\exp(E_N)$ in the chosen
bases, by the fixed local duality maps and
Lemma~\ref{lem:row-paths}.
The sum of the absolute values of the scalar factors in
\eqref{motion:extract} on the circles is bounded by
$\exp(C_*R(1+|\log A|))$ since the lists in \eqref{iso} are fixed.
Multiply \eqref{motion:extract} by $e^{tD'}\Delta_q(z')^{b_0}$
and apply Lemma~\ref{motion:bound} under the integrals.
We obtain the upper bound in \eqref{motion:boundeq} for the
left side of \eqref{motion:keep}, up to $E_N$.
This proves \eqref{eq:growth}.
\end{proof}

\subsection{Integration of the growth inequality}

\begin{proof}[Proof of Theorem~\ref{main}]
By Propositions~\ref{compat} and~\ref{extension}, we may replace
$U$ by its double commutant without changing $C$ or its grading.
For this new $U$, evaluation at $\vac$ identifies $W_0=\Hom_U(U,V)$
with the adjoint $C$-module, as in Section~\ref{sec:multiplicity}.
Since $0\in S$, Theorem~\ref{density} shows that $W_0$ is simple.
Thus $C$ is simple, since every ideal of $C$ is a submodule of
its adjoint module.

If $C/C_2(C)$ were infinite-dimensional, we could use
\eqref{eq:upperlower} and Proposition~\ref{growth} for arbitrarily
large $N$.
Put $w=t+s$. By convexity,
\[
 B_{m+2R}(w-s)\le(1-s/w)B_{m+2R}(w)+(s/w)B_{m+2R}(0).
\]
Use $B_{m+2R}(0)\le E_N$ in \eqref{eq:growth}, divide by
$B_{m+2R}(w)\ge B_m(w)\ge N^{1/3}$ and apply
$\log x\ge1-1/x$ to $x=B_{m+2R}(w)/B_m(w)$.
This gives
\[
 \log B_{m+2R}(w)-\log B_m(w)
 \ge\frac{\kappa s}{w}
      -K_0 A^3\frac{D_m(w)}{B_m(w)}-E_N N^{-1/3}.
\]
The functions $B_m$ are piecewise affine.
Hence by \eqref{eq:upperlower},
\[
 \int_{2T}^{3T}\frac{D_m(w)}{B_m(w)}\,dw
      =\log\frac{B_m(3T)}{B_m(2T)}=O(\log N).
\]
Since $s=2A/5$ and $A\asymp1/\log N$, integration gives
\begin{align*}
 &\int_{2T}^{3T}(\log B_{m+2R}(w)-\log B_m(w))\,dw\\
 \ge{}&\kappa s\log(3/2)-O(A^3\log N)-T E_N N^{-1/3}
 \ge c_1 A
\end{align*}
for a fixed $c_1>0$ and all sufficiently large $N$.
Summing for $m=1,1+2R,\ldots$ with $m+2R\le Q$, the integrals
telescope to at most $O(T\log N)=O((\log N)^2)$ by
\eqref{eq:upperlower}.
The lower bound is
$c_1 A\lfloor(Q-1)/(2R)\rfloor\asymp(\log N)^4$.
This contradiction proves that $C$ is \mbox{$C_2$-cofinite}.
\end{proof}

\section{Consequences for rational algebras}\label{sec:consequences}

\begin{proof}[Proof of Corollary~\ref{cor:intro}]
For (i) decompose $V$ as a direct sum of simple submodules of
its adjoint module. These are ideals by skew symmetry, and products
between distinct summands vanish. Only finitely many summands occur,
since $\vac$ has finite support and generates $V$. The projections
of the vacuum and the conformal vector give each summand the
structure of a simple vertex operator algebra. Thus we have a
finite product $V=\prod_j V^{(j)}$ with projections $p_j$.
The same argument applies to $U$. Each $p_j(U)$, with conformal
vector $p_j(\omega_U)$, is a rational quotient of $U$ since
admissible modules pull back along the projection. The gradings
and \eqref{intro:compat} pass to the quotients, as does
$C_2$-cofiniteness. Hence Theorem~\ref{main} applies to each
$p_j(U)\subset V^{(j)}$. We have
\[
 \Com_V(U)=\prod_j\Com_{V^{(j)}}(p_j(U)),\qquad
 R_{\Com_V(U)}=\prod_j R_{\Com_{V^{(j)}}(p_j(U))},
\]
since both the commutant condition and the $(-2)$-products
are computed componentwise. This proves (i).

For (ii), let $D=\Com_V(C)$ for the original inclusion. By
Propositions~\ref{compat} and~\ref{extension} this is a simple
rational $C_2$-cofinite extension of $U$ with $\omega_D=\omega_U$
and $L^D(j)=L^V(j)$ on $D$ for $j\ge-1$. Thus $D$ has CFT type.
The normalized invariant bilinear form of $V$ restricts to an
invariant form on $D$, since the operators $L(0)$ and $L(1)$
in the adjoint vertex operator agree on $D$. Its radical is
a proper ideal since the vacuum pairs to one with itself.
Simplicity gives self-contragredience of $D$. In particular $D$
is strongly rational. Now
\[
            C=\Com_V(D),\qquad D=\Com_V(C),\qquad
            \dim R_C<\infty
\]
by Proposition~\ref{extension} and Theorem~\ref{main}. These are
the remaining hypotheses of \cite[Theorem~6.11]{McR} for
$D\subset V$, so $C$ is strongly rational.
\end{proof}

The first assertion also admits a version for some nonsemisimple
ambient algebras. We give the extra condition on the ideals since
it is precisely what makes the successive quotients into modules
for a single coset.

\begin{proposition}\label{prop:filtration}
Retain the hypotheses of Theorem~\ref{main} except the simplicity
of $V$, and assume $\omega_V-\omega_U\in C$. Suppose
$V\supseteq J_1\supseteq\cdots\supseteq J_l=0$ are ideals with
$V/J_1$ a finite product of simple vertex operator algebras and
$(J_1)_nJ_i\subseteq J_{i+1}$ for $1\le i<l$ and all $n\in\Z$.
Then $C$ is $C_2$-cofinite.
\end{proposition}
\begin{proof}
Let $p:V\to V/J_1$ be the quotient. By Proposition~\ref{input:reg}
it has a $U$-linear section, which sends vectors killed by the
nonnegative $U$-modes to vectors with the same property. Thus
$p(C)=\Com_{V/J_1}(p(U))$. The argument with projections in
Corollary~\ref{cor:intro}(i) gives $C_2$-cofiniteness of $p(C)$.

Set $I_i=C\cap J_i$. Each $I_i/I_{i+1}$ is a $p(C)$-module,
since every mode of $I_1$ sends $I_i$ into $I_{i+1}$. Its
grading is inherited from $V$ since $L^U(0)$ kills $C$ and the
coset conformal vector maps to that of $p(C)$. By
Proposition~\ref{input:reg}(i) the module is $C_2$-cofinite.
Each product $p(a)_{-2}(b+I_{i+1})$ with $a\in C$ and $b\in I_i$
lifts to $a_{-2}b\in I_i\cap C_2(C)$. Consequently the images of
the $I_i$ in $R_C$ have finite-dimensional successive quotients.
Since the first quotient is $R_{p(C)}$, we conclude that
$\dim R_C<\infty$.
\end{proof}

\phantomsection

\bigskip
\noindent\textsc{Pingzhi Lin}\\
Fuwei Escort Agency, Fuzhou, China\par

\end{document}